\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo}
\usepackage[width=156mm,top=26mm,bottom=26mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{microtype,xcolor,fancyhdr,titlesec}
\usepackage[hypertexnames=false]{hyperref}
\definecolor{ink}{RGB}{24,49,65}
\definecolor{link}{RGB}{16,81,101}
\hypersetup{colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
  pdftitle={Least common multiples of cubic and quartic polynomial values},
  pdfauthor={Alexei Entin (Contributor), ChatGPT 6.3 Astra (AI author)},
  pdfsubject={Cilleruelo's conjecture under an integral form of Vojta's conjecture},
  bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=1}
\usepackage{bookmark}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection.}{.6em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection.}{.55em}{}
\titlespacing*{\section}{0pt}{2.1ex plus .4ex minus .25ex}{1.1ex}
\titlespacing*{\subsection}{0pt}{1.65ex plus .3ex minus .25ex}{.65ex}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\theoremstyle{definition}
\newtheorem*{hypothesis}{Hypothesis V}
\newtheorem*{effhypothesis}{Hypothesis $\mathrm V_{\mathrm{eff}}$}
\newtheorem*{statusremark}{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\OO}{\mathcal O}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Cset}{\mathcal C_f}
\newcommand{\Sset}{\mathcal S_f}
\newcommand{\W}{\mathcal W}
\DeclareMathOperator{\Nrm}{N}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\e}{e}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator*{\lcm}{lcm}
\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\Res}{Res}
\newcommand{\lead}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\newcommand{\sref}[1]{Section~\ref{#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\small\scshape\color{link} 18 December 2026\par}
\vspace{9pt}
{\fontsize{23}{27}\selectfont\bfseries\color{ink}
Proof of the Cilleruelo conjecture on the LCM of polynomial values for cubics and quartics\par}
\vspace{5pt}

\vspace{11pt}
\begin{tabular}[t]{@{}c@{}}
\textbf{Alexei Entin}\\[-1pt]
{\small\itshape Contributor}\\[2pt]
{\small Tel Aviv University}\\[-1pt]
{\small\href{mailto:aentin@tauex.tau.ac.il}{aentin@tauex.tau.ac.il}}
\end{tabular}\hspace{14mm}%
\begin{tabular}[t]{@{}c@{}}
\textbf{ChatGPT 6.3 Astra}\\[-1pt]
{\small\itshape AI author}
\end{tabular}
\end{center}
\begin{abstract}
Let $f\in\mathbb Z[X]$ be an irreducible polynomial of degree $d\ge 2$ and denote
$$L_f(N)=\mathrm{lcm}(f(1),f(2)\ldots,f(N)),\quad\ell_f(N)=\mathrm{rad}\,L_f(N).$$
Cilleruelo conjectured that for fixed $f$ and $N\to\infty$ we have
$$\log L_f(N)\sim (d-1)N\log N$$ and Sah made the stronger conjecture
$$\log\ell_f(N)\sim (d-1)N\log N.$$

Assuming Vojta's height inequality conjecture, AI-generated proofs of which were recently obtained by Alp\"oge and OpenAI, we prove that the Cilleruelo and Sah conjectures hold for $d=3,4$ (the case $d=2$ is much easier and was obtained by Cilleruelo and Sah). 
\\ \\
The new results in this paper were obtained by ChatGPT 6.3 Astra under the guidance of the contributor and reviewed by Claude Opus 5.5. The abstract is written by the contributor and the rest of the paper was written by ChatGPT under the guidance of the contributor. The paper was not reviewed by a human.
\end{abstract}

\section{Introduction}\label{sec:intro}
Throughout, $f\in\Z[X]$ is irreducible over $\Q$ and
$d=\deg f\in\{3,4\}$. For integers $N\ge 2$ put
\[
 L_f(N)=\lcm_{1\le n\le N}|f(n)|,\qquad
 \ell_f(N)=\rad L_f(N)=\prod_{p\mid L_f(N)}p .
\]
Cilleruelo \cite{Cilleruelo} conjectured that $\log L_f(N)\sim(d-1)N\log N$.
Maynard and Rudnick \cite{MR} proved the correct order of magnitude.
Sah \cite{Sah} obtained the lower bound $(1-o(1))N\log N$ and predicted
the same asymptotic for $\log\ell_f(N)$ as for $\log L_f(N)$.
In units of $N\log N$, Entin \cite[Theorem~1]{Entin} obtained
lower bounds for $\log\ell_f(N)$ with constants $1$ in degree three
and $3/5$ in degree four. For $f=g\circ h$ with $g,h\in\Z[X]$
quadratic, his Corollary~1.5 and Theorem~3 give $3/2$ for
$\log L_f(N)$ and $1$ for $\log\ell_f(N)$, respectively.
For monic even quartics Technau \cite[Theorems~1.2--1.3]{Technau}
obtained $3/2$ and $3/5$, respectively. For averages over constant
shifts see Rudnick and Zehavi \cite{RZ}, and for families over number
fields see Viglino \cite{Viglino}.

We use the following form of Vojta's conjecture \cite{Vojta}.
Heights are logarithmic.
\begin{hypothesis}
Let $Y/\Q$ be smooth, projective and geometrically integral, $D$ a
reduced simple normal crossings divisor, and $A$ an ample divisor.
Fix a finite set $S$ of places containing infinity and a proper model
$(\mathcal Y,\mathcal D)$ of the pair outside $S$, with $\mathcal D$
the closure of $D$. For each $\eps>0$ there is a proper closed
subset of $Y$ outside which every $y\in(Y\setminus D)(\Q)$ whose
reductions avoid $\mathcal D$ outside $S$ satisfies
\begin{equation}\tag{V}\label{eq:vojta}
 h_{K_Y+D}(y)\le \eps h_A(y)+O(1).
\end{equation}
\end{hypothesis}

\begin{statusremark}[Status of Hypothesis V, 18 December 2026]
Alpöge, Anonymous and Claude \cite{AAC} and OpenAI \cite{OAIV,OAI383}
have announced proofs of the truncated Vojta inequality for points
of bounded degree. These announcements are unrefereed. Sutherland
\cite{SuthO,SuthA} reports that the Lean proofs passed independent
checks against the specified formal statements. These checks do not
establish that the formal statements agree with their geometric
formulations. We keep the geometric hypotheses explicit throughout.

To see the implication of the announced geometric statement,
apply \cite[Conjecture~2.3, (2.3.1)]{VojtaABC} over $\Q$ with
degree bound one. The ample divisor $A$ is big, and the logarithmic
discriminant of $\Q(y)=\Q$ is zero. For our fixed model this gives
\[
 h_{K_Y+D}(y)\le
 \sum_{\substack{p\notin S\\ \bar y_p\in\mathcal D(\F_p)}}\log p
 +\eps h_A(y)+O(1).
\]
Here $\bar y_p$ is the reduction of the unique extension over
$\Z_p$ given by properness. Each prime of contact contributes once
to the truncated count. A different model changes the sum by
$O(1)$, since two models agree away from finitely many primes.
For the points of Hypothesis V the displayed sum is empty on
the chosen model, giving exactly \eqref{eq:vojta}.
\end{statusremark}

\begin{effhypothesis}
Given projective equations over $\Q$ for $Y$ and $D$, the ample
divisor $A$, a finite list $S$ and equations and gluing data for
the proper model in Hypothesis V, explicit height presentations
and a rational $\eps>0$, an algorithm returns homogeneous equations
over $\Q$ for a proper closed subset $Z_{\rm exc}\subsetneq Y$
and a rational constant $C_V$ such that
\begin{equation}\tag{$\mathrm V_{\mathrm{eff}}$}\label{eq:veff}
 h_{K_Y+D}(y)\le\eps h_A(y)+C_V
 \quad\text{for all points of Hypothesis V outside }Z_{\rm exc}.
\end{equation}
A height presentation specifies a difference of logarithmic
projective heights by giving the morphisms in coordinates and
identifying the difference of the pulled-back hyperplane classes
with the required line bundle. Use the logarithm of the maximum
absolute coordinate of a primitive integral vector, with the
constant map to $[1]$ allowed.
\end{effhypothesis}

This is the computational input we need. It is motivated by the
effective assertion in \cite{OAI383}. We make no identification
of its formal encoding with the data above.

\begin{theorem}\label{thm:main}
Assume \eqref{eq:vojta}. For every fixed $f\in\Z[X]$ irreducible over
$\Q$ of degree three or four, with no restriction on its Galois group, we have as $N\to\infty$
\[
 \log L_f(N)\sim\log\ell_f(N)\sim
 \begin{cases}
  2N\log N & \text{if }\deg f=3,\\
  3N\log N & \text{if }\deg f=4.
 \end{cases}
\]
Moreover, $0\le \log L_f(N)-\log\ell_f(N)\ll_f N$.
\end{theorem}

\noindent
Under \eqref{eq:veff}, both asymptotics have a computable modulus of
convergence. See the \hyperref[rem:effective]{remark on effectivity}
in \sref{sec:account}.

A prime $p>N$ is a \emph{collision} if it divides two distinct terms
of the list, indexed by $x\ne y$. Write $\Cset(N)$ for these primes and put
\[
 \Sset(N)=\{1\le x\le N : p^2\mid f(x)\text{ for some prime }p>N\}.
\]
For $p>N$, collisions control the loss from the product to the LCM
and $\Sset(N)$ the further loss to the radical. In the averaged
setting Viglino \cite[Theorem~5 and Remark~2]{Viglino26} assumes
a bound on the mean collision loss and a dispersion estimate.
Here we estimate the collisions for each fixed $f$.

\begin{theorem}\label{thm:far}
Assume \eqref{eq:vojta}. For every fixed $\delta>0$ put
$\eta=\min(\delta,1)^2/(72d^3)$. Then
\[
 \#\{p\in\Cset(N):p>N^{1+\delta}\}+\#\Sset(N)
       \ll_{f,\delta} N^{1-\eta}.
\]
\end{theorem}

The next theorem and its corollary are unconditional.
\begin{theorem}\label{thm:near}
For each fixed $f\in\Z[X]$ irreducible over $\Q$ of degree three
or four there exists $c=c(f)>0$ such that, uniformly for
$P\ge 2$ and $1\le X\le P$,
\begin{equation}\label{eq:near}
 \#\{P<p\le 2P : p\mid f(n)\text{ for some }1\le n\le X\}
 \ll_f \frac{X}{\log P}+P^{1-c}.
\end{equation}
\end{theorem}

The scale of \eqref{eq:near} matters. With $X=N$ we must sum the
estimate over a number of dyadic intervals proportional to $\log N$.
Qualitative equidistribution for fixed intervals would give no such
control when $X/P$ tends to zero. For distribution over general
moduli see Hooley \cite{Hooley} and Kowalski and Soundararajan
\cite{KS}. The prime-modulus precedents in degree two are due
to Duke, Friedlander and Iwaniec \cite{DFI} and Tóth \cite{Toth}.
A related question for prime moduli occurs in
Heath-Brown's work on $X^3+2$ \cite[\S10, (10.7)]{HBcubic}.

\lead{Large prime factors}
Summing \eqref{eq:near} bounds the share of the product accounted
for by primes just above the length of the interval. Write $P^+(a)$ for the largest prime factor of $|a|$,
with $P^+(\pm1)=1$.

\begin{corollary}\label{cor:large}
Let $f\in\Z[X]$ be irreducible over $\Q$ of degree $d=3$ or $4$.
For each $0<\varrho<1-1/d$ there exists $\delta=\delta(f,\varrho)>0$
such that for all sufficiently large real $x$,
\[
 \#\{x<n\le2x:P^+(f(n))>(2x)^{1+\delta}\}\ge\varrho x .
\]
In particular, for some $\delta_f>0$ and all $x\ge x_0(f)$,
\[
 P^+\!\left(\prod_{1\le n\le x} f(n)\right)>x^{1+\delta_f}.
\]
Neither assertion requires \eqref{eq:vojta}.
\end{corollary}

For arbitrary degree $d\ge2$, Tenenbaum \cite[Théorème~2]{Tenenbaum}
obtained the product bound with threshold $x\exp((\log x)^\alpha)$
for every $0<\alpha<2-\log 4$. For bounds on the proportion with all
prime factors at most $x$ see Mine \cite[Theorem~1.1]{Mine}.
For cubics see Hooley \cite{HooleyCubic}. Heath-Brown
\cite{HBcubic} proved a positive-proportion estimate for $X^3+2$,
Irving \cite{Irving} improved the exponent, and Ermoshin
\cite{Ermoshin} treated all monic irreducible cubics.
For quartics, Dartyge \cite{Dartyge} treated $X^4-X^2+1$ and
de la Bretèche \cite{Bret} treated even monic quartics with Klein
four group. Dartyge and Maynard \cite[Theorem~1.1]{DM} proved a
positive-proportion result for monic quartics with group $C_4$ or
$D_4$. Corollary~\ref{cor:large} includes the $A_4$ and $S_4$ cases.

\lead{Why the Galois group does not restrict the argument}
The ternary sextic in \cite[\S1 and Lemma~5.8]{DM} is, up to sign,
our $Q(1,v)$ from \eqref{eq:minors}. Indeed, let $\xi_1,\ldots,\xi_4$
be the conjugates of a root $\xi$ of a monic irreducible quartic.
For $v=a_1\xi+a_2\xi^2+a_3\xi^3$ we have
\[
 Q(1,v)=\prod_{i<j}
 \bigl(a_1+a_2(\xi_i+\xi_j)+a_3(\xi_i^2+\xi_i\xi_j+\xi_j^2)\bigr).
\]
The six normalized linear factors are distinct, since the coefficients of
$a_2$ and $a_3$ in each factor determine the sum and
product of the corresponding roots. For $C_4$ and $D_4$ the two
orbits on pairs give a quadratic and a quartic factor. Dartyge
and Maynard use Type II estimates for the quartic factor to produce
a positive proportion of values with a suitable factorization.
For $A_4$ or $S_4$ the action on pairs is transitive, so the sextic
is irreducible. The corresponding Type II estimates are the
obstacle identified in \cite[\S1]{DM}.

We vary both $u$ and $v$. In the six coordinates of $u\wedge v$
the only equation is the Pl\"ucker relation. Appendix~\ref{sec:quartic}
turns it into orthogonality for a trace pairing and constructs
products of small algebraic integers satisfying it. This yields
$H^{8-o(1)}$ pairs of size $O(H)$ with smooth $Q(u,v)$, a family
that need not have positive density. Averaging over the multiplier
$t$ in \sref{sec:average} gives upper and lower representation
bounds with the same normalization. This is why such a family
suffices. An upper-bound sieve for the small roots then controls
the contribution from the intermediate primes in the
Chebyshev--Hooley argument. We do not need Type II estimates for
the irreducible ternary sextic.

\lead{Plan of the proof}
In \sref{sec:account} we deduce Theorem~\ref{thm:main} from the two
estimates and Corollary~\ref{cor:large} from Theorem~\ref{thm:near}
alone. The proof of Theorem~\ref{thm:far} in \sref{sec:height} writes
several arguments as $M_0+z_i$ in a short interval. The height of the
common endpoint $M_0$ enters only once. The exceptional set in the
height inequality produces plane curves, which can be treated uniformly.

The rest of the paper proves Theorem~\ref{thm:near}. We encode a root
modulo $p$ by an algebraic integer $\alpha$ of norm $mp$ for a bounded
integer $m$. On writing $t\alpha=ju+kv$, interpolation gives a periodic
approximation to the root divided by $p$. On the progressions in
\sref{sec:cancel} a period in the progression variable is
$k^{d-1}|Q(u,v)|$, where $Q$ is the product of the divided minors.
Section~\ref{sec:planes} constructs planes for which $Q$ has only
small prime factors. In degree three every nonzero bivector represents
a plane. In degree four Appendix~\ref{sec:quartic} enforces the
Pl\"ucker relation by counting pairs of orthogonal integral vectors.
Section~\ref{sec:average} shows that averaging over small $t$ makes those
planes available to almost all generators. Sections~\ref{sec:cancel}
and~\ref{sec:sieve} combine finite differences with an upper-bound sieve.

\lead{Notation}
Throughout, $p$ and $\ell$ denote primes, and implied constants may
depend on $f$. We write $v_p(n)$ for the exponent of $p$ in $|n|$
when $n\ne0$, and $\ell^j\parallel n$ when $v_\ell(n)=j$.
We use $\mu$ for the M\"obius function, $\phi$ for Euler's totient,
$\omega(n)$ for the number of distinct prime factors of $n$ and
$\tau(n)$ for its number of positive divisors. A positive integer is
$y$-smooth if every prime factor is at most $y$.
We put $\T=\R/\Z$, $\e(t)=\exp(2\pi i t)$ and $\e_q(t)=\e(t/q)$.

The following notation recurs in the proof of
Theorem~\ref{thm:near}. The scales of Appendix~\ref{sec:quartic}
are local to that argument.
\begin{center}
\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}ll@{}}
\hline
\textit{Symbols} & \textit{Role in Sections~\ref{sec:interp}--\ref{sec:sieve}}\\
\hline
$P,\ B=P^{1/d}$ & Prime scale and size of the generator $\alpha$\\
$m,\ t$ & Integer in $\Nrm(\alpha)=mp$ and multiplier in $t\alpha=ju+kv$\\
$H,\ J,\ T$ & Sizes of the basis vectors, slope coordinates and multiplier\\
$\W,\ W,\ \mathcal R$ & Family of bases, its size and $WJ^2/(HJ)^d$\\
$q,\ M,\ L$ & $|Q(u,v)|$, phase modulus $k^{d-1}q$ and progression step\\
$R,\ Y,\ \mathcal Z$ & Denominator cutoff, sieve level and sieve normalizer\\
\hline
\end{tabular}
\end{center}

\section{The loss from repeated primes}\label{sec:account}
We recall the reduction to repeated divisors, following
Maynard and Rudnick \cite[\S3]{MR} and Sah \cite[\S6]{Sah}.
Write $a_p=\sum_{n\le N}v_p(f(n))$ and
$b_p=\max_{n\le N}v_p(f(n))$, with $n$ positive. The logarithm of the
product of the $N$ absolute values is
\[
 \sum_p a_p\log p=dN\log N+O_f(N)
\]
by Stirling's formula. To remove the primes at most $N$, let $\rho(q)$
count the roots of $f$ modulo $q$. Outside a fixed finite set of primes,
$\rho(p^j)=\rho(p)$ for every $j\ge 1$ by simple lifting. At any remaining
prime the root counts are bounded in terms of $f$. Indeed, a B\'ezout
identity for $f,f'$ bounds $v_p(f'(n))$ by a constant $C_p$ when
$v_p(f(n))$ is large. For $j>2C_p$ sufficiently large, Hensel's lemma
puts each root modulo $p^j$ within a class modulo $p^{j-C_p}$ of one of
at most $d$ roots in $\Z_p$.

Counting in residue classes for $p^j\le C_fN^d$ now gives
\begin{equation}\label{eq:small}
 \sum_{p\le N}a_p\log p
 =N\sum_{p\le N}\frac{\rho(p)\log p}{p}+O_f(N)
 =N\log N+O_f(N).
\end{equation}
The rounding errors total $O_f(\pi(N)\log N)$ and the main terms from
$j\ge2$ total $O_f(N)$. For the last equality apply the
number-field Mertens estimate \cite[Theorem~1, (A1)--(A2)]{GL} to
$K=\Q(\xi)$, where $f(\xi)=0$. If $a$ is the leading coefficient,
$a\xi$ is integral. Away from primes dividing $a$ or the index of
$\Z[a\xi]$ in the maximal order, factoring the minimal polynomial
of $a\xi$ modulo $p$ identifies $\rho(p)$ with the number of
degree-one prime ideals above $p$. The contribution of higher
degrees is $O_f(\sum_p(\log p)/p^2)$. Also
$\sum_{p\le N}b_p\log p\ll_f N$, by bounding each summand by $O_f(\log N)$.

For $p>N$ at most $d$ indices contribute, once $N$ is large. Hence
\begin{equation}\label{eq:loss}
 \log L_f(N)=(d-1)N\log N
       -\sum_{p\in\Cset(N)}(a_p-b_p)\log p+O_f(N).
\end{equation}
Each term in the loss lies between $\log N$ and $O_f(\log N)$.
For each $p>N$ with $b_p\ge2$, charge $(b_p-1)\log p$ to one
index attaining the maximum. Such indices belong to $\Sset(N)$,
and the total charge at $n$ is at most $\log|f(n)|$. Conversely,
choose one witnessing prime for every $n\in\Sset(N)$. Each such
prime is chosen at most $d$ times and contributes at least $\log N$
to the difference. Thus for all sufficiently large $N$,
\begin{equation}\label{eq:rad}
 \frac{\#\Sset(N)}{d}\log N
 \le\log L_f(N)-\log\ell_f(N)\ll_f N+\#\Sset(N)\log N .
\end{equation}

\lead{Background on large squares}
The following comparisons are independent of the proof below.

Under $abc$, Granville \cite[\S4, Theorem~8, p.~1001]{Granville}
gives $\#\Sset(N)=o(N)$. Apply his theorem to the irreducible form
$Y^df_0(X/Y)$, where $f_0$ is the primitive part of $f$, with
side lengths $N$ and $1$. Then $Y=1$ and primes $p>N$ do not
divide the content for large $N$. By \eqref{eq:rad} and the lower
bound $\log L_f(N)\gg_f N\log N$ of \cite{MR}, this gives
$\log\ell_f(N)\sim\log L_f(N)$ as observed by Entin and Landsberg
\cite[Remark~6.2]{EL}.

Under the truncated Vojta inequality for rational points, Ma Yicen
\cite[Theorem~1]{Ma} obtains $\#\Sset(N)\ll_f N^{1-c_f}$ for some
$c_f>0$ in every degree. Take one variable, side length $N$ and
$\eta=1$ in the second assertion. By \eqref{eq:rad} this already
implies $\log L_f(N)-\log\ell_f(N)\ll_f N$ under that hypothesis.
Ma also groups nearby points. Our proof in \sref{sec:height} uses
\eqref{eq:vojta} and gives an explicit exponent for both squares
and collisions.

For the cubic squarefree sieve see Erd\H os \cite{Erdos},
Hooley \cite{HooleyPower,HooleySq} and Helfgott \cite{Helfgott}.
For cubics an unconditional power saving for $\#\Sset(N)$ follows
from Reuss \cite[proof of Lemma~3 and \S6]{Reuss}. Take $a=p$ in his
bound for triples $f(n)=a^2b$ with $a$ squarefree and large, which
does not require positivity of the local product. After adjusting the
sign so the leading coefficient $c$ is positive, one can use the
monic polynomial $g(T)=c^2f(T/c)$, since $p^2\mid g(cn)$ and
$p>N>(cN)^{1-\sigma}$ for fixed small $\sigma>0$ and large $N$.

For a primitive quartic with positive leading coefficient, the
unrefereed preprint \cite[Proposition~1.4]{OAISq} states a bound
$O_f(U^{1-c_f})$, for some $c_f>0$, on the number of $U<n\le 2U$
with $p^2\mid f(n)$ for some $p>U$.
On a dyadic interval $U<n\le2U$ with $U\le N$ one has $p>U$.
Summing these bounds preserves a power saving. Tomar
\cite[Theorem~2.12 and Proposition~4.3]{Tomar} also treats
$U^{1-10^{-6}}<p\le U$ under his Hypothesis~H.
The leading constant in the LCM asymptotic still requires control
of the primes shared by distinct terms, by \eqref{eq:loss}.

\lead{The intermediate primes}
For real $X\ge2$ let $\mathcal P_f(X,\delta)$ consist of primes
$X<p\le X^{1+\delta}$ dividing at least one $f(n)$ with $1\le n\le X$.
Fix $0<c<1$ as in \eqref{eq:near}. For $0<\delta<c/2$, cover this
range by intervals $(P,2P]$ with $P=2^jX$, $j\ge0$, $P<X^{1+\delta}$.
There are at most $1+\delta\log X/\log 2$ intervals. The main terms
of \eqref{eq:near} are each $O_f(X/\log X)$ and the errors form
a geometric sum. It follows unconditionally that
\begin{equation}\label{eq:middle}
 \#\mathcal P_f(X,\delta)\ll_f
 \delta X+\frac{X}{\log X}+X^{(1+\delta)(1-c)} .
\end{equation}
The constant is independent of $\delta$.

\newpage
\begin{proof}[Proof of Corollary~\ref{cor:large}]
The logarithm of $\prod_{x<n\le2x}|f(n)|$ is $dx\log x+O_f(x)$.
The contribution of $p\le2x$, counting multiplicities, is
$x\log x+O_f(x)$. Indeed subtract \eqref{eq:small} at $\lfloor x\rfloor$
from the same formula at $\lfloor2x\rfloor$ and remove the contribution
from $n\le x$ and $x<p\le2x$. The latter is $O_f(x)$, since each
such prime divides at most $d$ of the values, with weight at most
$\log|f(n)|\le d\log x+O_f(1)$ at each, and $\pi(2x)\ll x/\log x$.

Likewise each $p>2x$ contributes $O_f(\log x)$ to the dyadic
product. By \eqref{eq:middle} at $X=2x$ and
$(1+\delta)(1-c)\le1-c/2$, the primes $2x<p\le(2x)^{1+\delta}$
contribute at most $C_f\delta x\log x+O_f(x)$.
Thus the primes above $(2x)^{1+\delta}$ account for at least
\[
 (d-1-C_f\delta)x\log x-O_f(x).
\]
All such primes together contribute at most $d\log x+O_f(1)$
at any one index. Choose $0<\delta<c/2$ with
$C_f\delta<d-1-d\varrho$. Dividing gives the asserted count for
large $x$. Taking, for instance, $\varrho=1/2$ and applying this
count with $x/2$ in place of $x$ proves the product assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} from Theorems~\ref{thm:far}
and~\ref{thm:near}]
For fixed $0<\delta<c/2$, \eqref{eq:middle} with $X=N$ bounds all
collisions up to $N^{1+\delta}$. Theorem~\ref{thm:far}
handles all larger primes. Thus $\limsup_{N\to\infty}\#\Cset(N)/N\ll_f\delta$.
Let $\delta$ tend to zero and apply \eqref{eq:loss}. The claim for the
radical follows from \eqref{eq:rad} and Theorem~\ref{thm:far}, with any
one fixed $\delta$.
\end{proof}

\phantomsection\label{rem:effective}
\addcontentsline{toc}{subsection}{Effectivity of Theorem 1}
\lead{Remark on the effectivity of Theorem~\ref{thm:main}}
Assume \eqref{eq:veff}. Both outputs matter. In Lemma~\ref{lem:height} the constant controls
how large $N$ must be before the height inequality forces vanishing,
while the exceptional set gives a degree bound for the polynomial $\Gamma$
and hence for the curves in \sref{sec:curves}. The degree affects
the implied constant and threshold in Theorem~\ref{thm:far}. Its
exponent $\eta$ depends only on $d$ and $\delta$.

Here is the resulting quantitative statement. Given $f$ and a rational
accuracy $\tau>0$, one can compute $N_0(f,\tau)$ such that for every
$N\ge N_0(f,\tau)$,
\[
 \max_{F\in\{L_f,\ell_f\}}
 \left|\frac{\log F(N)}{N\log N}-(d-1)\right|<\tau .
\]
Indeed, for rational $0<\delta<c/2$ the preceding proof bounds the left
side by
\begin{equation}\label{eq:modulus}
 C_f\bigl(\delta+1/\log N+N^{-c/2}\bigr)
      + C_{f,\delta}N^{-\eta} .
\end{equation}
Here $(1+\delta)(1-c)\le 1-c/2$. The constants and exponents can
be computed as explained in \sref{sec:height} and at the end of
\sref{sec:sieve}. In particular $C_f$ is independent of $\delta$.
First choose $\delta$ so that $C_f\delta<\tau/4$, then take $N_0$ beyond the computable
thresholds of validity and large enough that each remaining term
is below $\tau/4$. For the difference
$\log L_f(N)-\log\ell_f(N)$, one fixed $\delta$ suffices in
\eqref{eq:rad}. The bound $N^{-\eta}\log N\le 1/(e\eta)$ makes the
implied constant in $O_f(N)$ computable as well.

This argument gives no $O_f(N)$ error term for either logarithm
separately. For example, taking $\delta\asymp 1/\log N$ makes
$N^{-\eta}$ tend to one. We have no estimate uniform in $\delta$
that makes the last term of \eqref{eq:modulus} small on this scale.

\clearpage
\section{Large primes and the height inequality}\label{sec:height}
For an integer $a$ put $h(a)=\log\max(1,|a|)$. We use one of two
polynomials $g(X)$, namely $f(X)$ for collisions and $X^2$ for squares.
The following form of the blowup construction keeps the same interval
endpoint for all the pairs. For the interpretation of gcds as heights
on blowups see Silverman \cite{Silverman}.

\begin{lemma}\label{lem:height}
Assume \eqref{eq:vojta}. Fix an integer $r\ge1$, $\zeta>0$ and one choice of $g$.
There are a nonzero polynomial $\Gamma\in\Q[M_0,z_1,w_1,\ldots,z_r,w_r]$
and a finite set of primes $S_0$ such that, for integral tuples with
$\Gamma\ne0$ and $g(w_i)\ne0$ for all $i$,
\begin{align}
 &\sum_{i=1}^r\sum_{p\notin S_0}
 \min\{v_p(f(M_0+z_i)),v_p(g(w_i))\}\log p \notag\\
 &\hspace{38mm}\le (1+\zeta)\left(h(M_0)+\sum_{i=1}^r
 (h(z_i)+h(w_i))\right)+O(1).
 \label{eq:gcd}
\end{align}
For rational $\zeta>0$, under \eqref{eq:veff} one can compute
$\Gamma$, $S_0$ and a bound for the additive constant.
\end{lemma}

\begin{proof}
Throughout the proof $f(M_0+z_i)\ne0$ for integral arguments because
$f$ has no rational root. Write $\mathbf t=(M_0,z_1,w_1,\ldots,z_r,w_r)$.
Take $\mathcal X=(\mathbf P^1)^{1+2r}$ in the indicated coordinates, with reduced
boundary $B_\infty$ at infinity. In the affine chart the change of variables
$x_i=M_0+z_i$ is invertible. We may thus modify each $(x_i,w_i)$-plane
independently and take the product with the $M_0$-line. In each plane the
goal is to make $(f(x),g(w))$ invertible so that its divisor is the
relative canonical divisor.

For $g=f$ one blowup suffices. The center $f(x)=f(w)=0$ is smooth of codimension two
by separability, and its exceptional divisor has coefficient one both in
the ideal divisor and in the relative canonical divisor. For $g(w)=w^2$
write $s=f(x)$, an \'etale coordinate near $f(x)=0$. Blow up $s=w=0$,
then blow up the intersection of the exceptional divisor with the strict
transform of $s=0$. The three charts have the following expressions, up to units
in the Jacobian column.
\[
 \begin{array}{c|c|c}
  (s,w)&\text{generator of }(s,w^2)&
  \det(\partial(s,w)/\partial(a,b))\\ \hline
  (a,ab) & a & a\\
  (a^2 b,ab)&a^2 b&a^2 b\\
  (ab^2,b)&b^2&b^2
 \end{array}
\]
This proves the assertion in both cases. The relative canonical divisors
add under the product.

Write $\mathcal U$ for the affine chart. The modification is projective
over $\mathcal U$, so it embeds as a closed subscheme of $\mathcal U\times\mathbf P^m$
for some $m$. Take its closure in $\mathcal X\times\mathbf P^m$, resolve
singularities, and principalize the inverse image of the boundary
\cite[Theorems~35--36]{Kollar}. Resolution preserves the smooth
open above $\mathcal U$ and principalization is supported over the boundary.
This gives a smooth projective
$Y$ with a birational morphism $\pi:Y\to \mathcal X$ and
$D=(\pi^{-1}B_\infty)_{\rm red}$ simple normal crossings.
The dense open on which $\pi$ is an isomorphism also gives geometric
integrality of $Y$. Pulling back a local basis of top logarithmic forms gives
\[
 K_Y+D=\pi^*(K_{\mathcal X}+B_\infty)+E,\qquad E\ge0.
\]
Indeed a boundary parameter pulls back to a monomial in local boundary
parameters times a unit, so its logarithmic differential has at most
logarithmic poles. Over the affine chart, $E$ is the sum of the divisors
computed above.

\lead{Local orders on a fixed model}
Spread out the projective morphism, divisors and ideal identities
over $\Z[S_0^{-1}]$, enlarging the finite set of primes $S_0$
as needed. Use the product of projective lines as the model of $\mathcal X$.
Above $\mathcal U$ the ideal of $E$ is the product of the pullbacks of
$(f(M_0+z_i),g(w_i))$ on this model. The boundary $D$ and every
component of $E$ supported over infinity lie above $B_\infty$,
including in the good fibers.

Whenever all $g(w_i)$ are nonzero, $\pi$ is an isomorphism near
$\mathbf t$ over $\Q$ and its lift $y$ is off $E$ and $D$. If the
tuple is integral, at each $p\notin S_0$ the lift extends over
$\Z_p$ by properness. Its image agrees by separatedness with the
section given by $\mathbf t$, which is affine even at the closed
point. Thus $y$ avoids $D$ and all boundary components of $E$
in reduction. The product of ideals above gives the exact order
\[
 \operatorname{ord}_p(y^*E)=
 \sum_{i=1}^r\min\{v_p(f(M_0+z_i)),v_p(g(w_i))\}.
\]

\lead{Presentations of the heights}
Choose $A$ sufficiently positive that $A$ and $A-E$ are very ample.
Let $s_E$ be the canonical section of $E$. Choose coordinates
$\tau_i$ for the embedding by $A-E$, and include the sections
$s_E\tau_i$ in a list giving an embedding by $A$. Let $\mathbf v$
be a primitive integral coordinate vector for $y$ in the latter
embedding and $\mathbf v'$ the subtuple for the $s_E\tau_i$.
Then $\mathbf v'$ represents the $\tau_i$-map. With $g_*$ the positive
gcd of its entries, the maximum norm gives
\[
 h_A(y)-h_{A-E}(y)=
 \log\|\mathbf v\|_\infty-\log\|\mathbf v'/g_*\|_\infty
 \ \ge\ \log g_* .
\]
Enlarge $S_0$ so that both lists generate their line bundles on the
model. At $p\notin S_0$, in local trivializations at least one
$\tau_i$ and at least one coordinate for $A$ are units. The local
$A$-vector therefore differs from $\mathbf v$ by a $p$-adic unit scalar.
It follows that $v_p(g_*)=\operatorname{ord}_p(y^*E)$, so $\log g_*$
dominates the left side of \eqref{eq:gcd}.

Put $H_*=\sum_j h(t_j)$, summing over the entries of $\mathbf t$.
Since $K_{\mathcal X}+B_\infty$ has degree $-1$ on each factor, we may take
\[
 h_{K_Y+D}(y)=h_A(y)-h_{A-E}(y)-H_* .
\]
This is a difference of projective heights. For the second height
take the Segre product of the $(A-E)$-map and all the base maps,
whose coordinates at $\mathbf t$ are $[1:t_j]$.

In the $A$-embedding choose a coordinate nonzero at the generic
point as the first. Write the ratios to it for $\pi^{-1}$ as
$u_j(\mathbf t)/v_j(\mathbf t)$, $1\le j\le n$, with integral
polynomials $u_j,v_j\in\Z[\mathbf t]$ and $v_j\ne0$. Set
\[
 P_0=\prod_{j=1}^n v_j,\qquad
 P_j=u_j\!\!\prod_{l\ne j} v_l,\qquad q=P_0\prod_{i=1}^r g(w_i).
\]
On the principal open $q\ne0$ the inverse is represented by
$[P_0:\cdots:P_n]$, since the two morphisms agree at the generic
point. Take $C=\max(1,\max_{0\le j\le n}\deg P_j)$, ignoring zero entries,
and let $C'$ be an integer upper bound for the logarithm of the
largest sum of absolute coefficients of any $P_j$. Evaluating at
an integral tuple gives
\[
 h_A(y)\le\log\max_j|P_j(\mathbf t)|\le C H_*+C'.
\]

Apply \eqref{eq:vojta} to the spread-out model above, with $S=S_0\cup\{\infty\}$
and tolerance $\zeta/C$. Write $C''$ for its additive constant and
choose a rational homogeneous polynomial $J_*$ in the $A$-coordinates
vanishing on the exceptional set but not identically on $Y$.
Then
\[
 \Gamma=q\,J_*(P_0,\ldots,P_n)
\]
is a nonzero polynomial by density, and its zero set contains the complement of
the principal open. At a tuple with $\Gamma\ne0$ the height comparison gives
\[
 \log g_*\le H_*+h_{K_Y+D}(y)
 \le (1+\zeta)H_*+C''+\zeta C'/C,
\]
as claimed.

\lead{Effectivity under \eqref{eq:veff}}
For rational $\zeta$, the construction supplies the required input.
Resolution and principalization in characteristic zero can be
performed algorithmically \cite{BGMW}. Search through positive
multiples of a fixed very ample divisor for $A$ until $A$ and
$A-E$ both give embeddings. One can test generation and separation
of points and tangent directions by elimination over $\overline\Q$.
The finitely many chart identities and generation tests hold away
from computable denominators, giving $S_0$. The height presentations
and rational inverse above are then explicit. From the equations
returned by \eqref{eq:veff}, transfer the exceptional set to the
$A$-embedding by elimination if necessary and select $J_*$ by testing
vanishing on $Y$. This computes $\Gamma$ and the returned bound for
$C''$ gives the asserted bound for \eqref{eq:gcd}.
\end{proof}

\subsection{From tuples to curves}
Put $\theta=\min(\delta,1)/3$. Choose an integer $r$ with
$r(\min(\delta,1)-\theta)>1$ and then a rational $\zeta>0$ so small
that
\[
 r(\min(\delta,1)-\theta)>1+\zeta\big(1+r(d+\theta)\big).
\]
Apply Lemma~\ref{lem:height} with these parameters separately for
the two choices of $g$. Henceforth $\Gamma$ and $S_0$ in each application
are fixed. Let $N$ be sufficiently large and put $W_0=\lfloor N^\theta\rfloor$.
Partition $[1,N]\cap\Z$ into blocks $x=M_0+z$, $1\le z\le W_0$, shortening
the last one if necessary. Carry out the following selections separately.
For collisions orient each pair so that $y<x$. At each eligible $x$
retain one witness $(w,p)=(y,p)$ with $p>N^{1+\delta}$ and
$p\mid\gcd(f(x),f(y))$. For
squares retain one $w=p>N$ with $p^2\mid f(x)$. In each selection the
left side of \eqref{eq:gcd} receives at least
\[
 h(w)+\min(\delta,1)\log N
\]
per pair once $N$ exceeds all primes in $S_0$. In the first
selection $\log p>(1+\delta)\log N\ge h(y)+\delta\log N$.
In the second, $2\log p=h(p)+\log p$. In both cases
$h(w)\le d\log N+O_f(1)$.

Since $h(M_0)\le\log N$ and $h(z)\le\theta\log N$, the excess of
the lower bound over the height term in \eqref{eq:gcd} is at least
\[
 \big[r(\min(\delta,1)-\theta)-1-\zeta(1+r(d+\theta))\big]\log N-O(1).
\]
This tends to infinity. Consequently \eqref{eq:gcd} fails for every
$r$-tuple from one block, repetitions allowed, once $N$ is large.
Thus $\Gamma$ vanishes on the $r$-fold Cartesian power of the retained
set of pairs $(z,w)$. Except at $O(1)$ values of $M_0$ a nonzero coefficient
of $\Gamma$ in the pair variables survives. In each such block
some nonzero polynomial over $\Q$ of degree at most
$\deg\Gamma$ vanishes on all retained pairs. Indeed,
write $V$ for the space of bivariate polynomials of degree at most
$\deg\Gamma$ and $\mathcal U_0$ for the retained set. An injection $V\to\Q^{\mathcal U_0}$ by
evaluation would give an injection $V^{\otimes r}\to\Q^{\mathcal U_0^r}$.
The nonzero specialization of $\Gamma$ is in this tensor product and
evaluates to zero, a contradiction.

\subsection{Counting points on the exceptional curves}\label{sec:curves}
We show that a curve of bounded degree contains $O(W_0^{1-\sigma})$
retained pairs for some fixed $\sigma>0$, uniformly in its coefficients.
Factor the equation over $\Q$. A component that splits over
$\overline{\Q}$ contributes $O(1)$ rational points by intersecting two
distinct conjugates. Vertical lines contribute at most one point each.
Consider a remaining absolutely irreducible factor $F(z,w)$,
taken primitive integral, and write $e=\deg F$. We have
$|w|\le U=C_fN^d$ for a suitable $C_f\ge1$. Put
\[
 B_0=\lfloor d/\theta\rfloor+1,\qquad L_0=2B_0,\qquad
 \gamma=1-\frac{1}{4B_0+2},\qquad \sigma=\frac{1}{4d^2 B_0}.
\]
Then $1\le W_0\le U\le W_0^{B_0}$ for all sufficiently large $N$
and $\gamma<1-\sigma$. The same parameters work for every
component, regardless of $\deg\Gamma$.

\lead{Curves other than graphs of degree at most $L_0$}
Let $F^{\rm hom}(x_0,z,w)$ be the homogenization
of $F$ and set $\Xi_F=\max\{W_0^iU^j:[z^iw^j]F\ne0\}$.
Write $\mathcal N_F$ for the number of primitive integral triples
on $F^{\rm hom}=0$ with $|x_0|\le1$, $|z|\le W_0$, $|w|\le U$.
The unequal-box estimate of Heath-Brown \cite[Theorem~15]{HBcurve},
in the form \cite[(3)]{BHB}, gives
\[
 \mathcal N_F\ll_{e,\epsilon'} U^{\epsilon'}
       \exp\!\left(\frac{\log W_0\,\log U}{\log\Xi_F}\right)
 \qquad(\epsilon'>0).
\]
This includes points at infinity and each affine point via $x_0=1$.
For the earlier general projective bound see
\cite[Theorem~3]{HBannals}. Here $\Xi_F\ge W_0U$ since $F$
either contains a monomial divisible by $w^2$ or $zw$, or defines
a graph of degree $>L_0$, in which case $W_0^{L_0+1}\ge W_0U$. Thus the exponential is at most
$W_0^{B_0/(B_0+1)}$, and a sufficiently small $\epsilon'$ gives
$O_{e,B_0}(W_0^\gamma)$.

We give a direct proof of this last bound for the affine points
to make its constants effective. The $m_0=L_0+2$ monomials $1,z,\ldots,z^{L_0},w$
are independent modulo $F$. A nonzero relation without $w$ would
make the curve vertical. One involving $w$ would give a graph
$w=\varphi(z)$ of degree at most $L_0$. We have
\[
 \frac{L_0(L_0+1)/2+B_0}{\binom {m_0}2}
 =\frac{2B_0}{2B_0+1}<\gamma .
\]
For points in one smooth residue class on $F=0$ modulo a prime
$p>W_0^\gamma$, every $m_0$-row evaluation determinant is divisible by
$p^{\binom {m_0}2}$. Indeed, about one of the points the implicit
function theorem over $\Z_p$ expands each monomial in a common
parameter in $p\Z_p$, with integral coefficients. By multilinearity,
only distinct powers of that parameter contribute to the determinant.
Its absolute value is at most $m_0!\,W_0^{L_0(L_0+1)/2+B_0}$, so it
vanishes for sufficiently large $W_0$. A nonzero linear combination of
the monomials thus vanishes on the class. B\'ezout bounds its number
of points by $eL_0$.

For the choice of primes suppose there are more than $e^2$ points,
the complementary case being immediate. B\'ezout shows that evaluation
on these points in degree at most $e$ has kernel spanned by $F$.
Put $s_e=\binom{e+2}{2}$. The signed maximal minors of $s_e-1$
independent rows give a nonzero integral multiple of the primitive
coefficient vector. Hence the coefficients are bounded by
$(s_e-1)!\,W_0^{B_0e(s_e-1)}$, and each partial derivative at a point
by $e\,s_e!\,W_0^{B_0e s_e}$. Take an integer $K$ with
$K\gamma>B_0e s_e+1$. By Bertrand's postulate, successive dyadic
intervals starting at $\lceil W_0^\gamma\rceil$ supply $K$ primes
whose product exceeds this bound for large $W_0$. Every nonsingular
point is smooth modulo at least one of them. There are at most $ep$
classes per prime by the polynomial zero bound over $\F_p$, since
$F$ is primitive, and at most $e(e-1)$ singular points by B\'ezout.
This gives the claimed effective $O_{e,B_0}(W_0^\gamma)$ bound.

\lead{Graphs of degree at most $L_0$}
A constant $w$ permits $O_f(1)$ choices of
$x$ since $p>N$ and each nonzero $f(w)$ has only $O_f(1)$ prime divisors
above $N$ in the collision case, while $w$ itself fixes $p$ in the square
case. Suppose $w=\varphi(z)$, with $\varphi\in\Q[Z]$ of degree
$1\le k\le L_0$, has at least $W_0^{1-\sigma}$ hits. Some $k+1$ abscissas lie in an interval of length $O_k(W_0^\sigma)$,
since there are at least $W_0^{1-\sigma}-k$ consecutive groups of $k+1$
ordered abscissas and their spans sum to at most $kW_0$. Interpolation at these integers gives
\[
 b\varphi\in\Z[Z],\qquad
 1\le b\ll_k W_0^{\sigma k(k+1)/2}
 \le W_0^{(2B_0+1)/(4d^2)}\le N^{3/(4d)} .
\]
Here $b$ is the absolute Vandermonde determinant of the chosen
abscissas. We used $k\le 2B_0$ and
$\theta(2B_0+1)\le2d+3\theta\le2d+1<3d$.
Cramer's rule also bounds the coefficients of $b\varphi$ by $N^{O(1)}$,
since the ordinates are bounded by $U$. Let $f_0$ be the primitive part of $f$, and
$F_{M_0}(Z)=f_0(M_0+Z)$, still primitive and irreducible.

\lead{Square divisors}
At a hit $z$ we have $p\mid F_{M_0}(z)$ and $b\varphi(z)=bp$.
Hence $p\mid\Res_Z(F_{M_0},b\varphi)$. A nonzero resultant
is of size $N^{O(1)}$, allowing only $O(1)$ primes larger than $N$, each
with at most $d$ possible indices. A zero resultant gives
$F_{M_0}\mid b\varphi$ over $\Z$ by Gauss's lemma. At a hit this would give
$p^2\mid bp$, since $p$ is prime to the fixed content of $f$,
contrary to $b<p$.

\lead{Collisions}
Here $p$ divides both $F_{M_0}(z)$ and $b^df(\varphi(z))=b^df(y)$.
Use $\Res_Z(F_{M_0},b^d f(\varphi))$ instead. The same bound applies if it is
nonzero. Otherwise $\varphi(\alpha-M_0)=\beta$ for roots $\alpha,\beta$ of $f$.
Since $\beta\in\Q(\alpha)$, it equals $R_0(\alpha)$ for a unique
$R_0\in\Q[X]$ of degree $<d$ for this pair of roots. There are only
finitely many such $R_0$, computable by finding the roots of $f$ in
$\Q[X]/(f_0)$ and writing them in the power basis. Let $b_0$ clear
their denominators. Then
\[
 F_{M_0}(Z)\mid b_0 b\big(\varphi(Z)-R_0(M_0+Z)\big)\quad\text{in }\Z[Z].
\]
At a hit $p\mid f(x)$ implies $x\gg_f N^{1/d}$. Since $1\le y<x$,
the right side at $Z=z$ is $O_f(bx^{d-1})=o(x^d)$, uniformly in
the graph, because $b/x\ll_{f,\delta}N^{-1/(4d)}$. As $|F_{M_0}(z)|=|f_0(x)|\asymp_f x^d$,
divisibility forces $y=R_0(x)$. A constant $R_0$
would give a rational root. Degree at least two gives $|R_0(x)|>x$ for
all large $x$. A nonconstant rational affine map taking one root to
another permutes all the roots by conjugacy, and so has finite order.
It is the identity or $X\mapsto c_0-X$ with fixed $c_0\in\Q$. Neither
is compatible with $1\le y<x$ for large $x$.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:far}]
The $O(1)$ exceptional blocks cost at most $O(W_0)$ indices. Each
selection therefore retains $O((N/W_0+1)W_0^{1-\sigma}+W_0)$ indices in all.
A single $f(x)$ has only $O_f(1)$ prime divisors above $N$. This recovers
all collision primes at a bounded cost. Since $B_0\le 2d/\theta$,
\[
 \theta\sigma=\frac{\theta}{4d^2B_0}\ge\frac{\theta^2}{8d^3}
 =\frac{\min(\delta,1)^2}{72d^3}=\eta,\qquad 1-\theta\ge\eta.
\]
The claimed estimate follows. The degrees and number of components
are bounded in terms of $\deg\Gamma$, so all constants here are computable
for rational $\delta$ under \eqref{eq:veff}.
\end{proof}

\section{Prime ideals and interpolation on a line}\label{sec:interp}
We begin the unconditional proof of Theorem~\ref{thm:near}. After a
change of sign let the leading coefficient of $f$ be $a>0$. The
polynomial $a^{d-1}f(X/a)$ is monic, integral and irreducible.
Replacing $n$ by $an$ in \eqref{eq:near} costs a fixed factor, since
for $aX>P$ the estimate follows from $\pi(2P)\ll P/\log P$.
In the rest of the proof we therefore assume $f$ monic.

\subsection{Representing a prime}
We use the ideal description of roots of congruences. For related
parametrizations see Welsh \cite{Welsh} and, for their use in estimates
for prime factors, \cite{HBcubic,DM}. The bounded multiplier below
lets us work in a power basis even when the order is nonmaximal.

Put $B=P^{1/d}$, let $\xi$ be a root of $f$ and write
$K=\Q(\xi)$ and $\OO=\Z[\xi]$. Use the power basis to identify
$\OO$ with $\Z^d$, with maximum norm $|\cdot|$ on coordinates.
Write $\Nrm$ for the signed field norm, and $u_i$ for the image of
$u\in K$ under the $i$th embedding into a fixed splitting field.
The conjugates of $\xi$ are $\xi_1,\ldots,\xi_d$.

For sufficiently large $P$, a root $r$ modulo $p\in(P,2P]$ determines
a prime ideal $\mathfrak p$ of the maximal order of norm $p$ with
$\xi\equiv r\bmod\mathfrak p$, since $p\nmid\disc(f)$.
Consider all polynomials of degree $<d$ with coefficients in
$\{0,\ldots,\lfloor p^{1/d}\rfloor\}$. There are more than $p$ of
them, so two have the same value at $r$ modulo $p$. Evaluating their
difference at $\xi$ gives a nonzero $\alpha\in\OO\cap\mathfrak p$.
Its conjugates are $O_f(B)$, so $p\mid\Nrm(\alpha)$ and
$0<|\Nrm(\alpha)|\ll_f P$. Thus we have
\begin{equation}\label{eq:gen}
 \alpha\in\OO\cap\mathfrak p,\qquad |\alpha|\le CB,\qquad
 \Nrm(\alpha)=mp
\end{equation}
for $m$ in an effectively bounded set of nonzero signed integers.
We call such an $\alpha$ a \emph{prime generator} for short.
Its principal ideal may contain other prime factors. For fixed $m$,
$\alpha$ determines $p$ and the unique prime ideal over $p$ dividing
$(\alpha)$, since $p\nmid m$ for large $P$. This recovers $r\bmod p$.
Choose one generator per root and count separately for each $m$.
Fix a finite set $S$ of primes containing the divisors of $m\disc(f)$
and all sufficiently small primes.

\lead{Counting divisors in a box}
We record an effective bound used below. Let $K'$ be a fixed number
field of degree $e$ and $\beta$ a nonzero algebraic integer in $K'$
with $|\Nrm_{K'/\Q}\beta|\le U^C$ for $U\ge2$ and fixed $C>0$.
There are $U^{o(1)}$ integral divisors $t$ of $\beta$ satisfying
$|\sigma(t)|\le U^C$ at every embedding $\sigma$.
Indeed, the number of ideal divisors of $(\beta)$ is at most
$\tau(|\Nrm_{K'/\Q}\beta|)^e$ by prime ideal factorization.
Every conjugate of $t$ has modulus at least $U^{-C(e-1)}$ by the
norm inequality. Divide the ranges of these moduli into dyadic
intervals, giving $O_{e,C}((1+\log U)^e)$ boxes. Two generators of the
same ideal in one box have unit ratio of modulus at most two at
every embedding. There are only $O_e(1)$ such units, since the
coefficients of their monic minimal polynomials are bounded in terms
of $e$. This proves the bound. Counting in the maximal order also
bounds the count in any suborder. We use the estimate componentwise
for products of fields when every component of $\beta$ is nonzero.

\subsection{An integral interpolation polynomial}
For $u,v\in\OO$ and $s=\binom d2$ define
\begin{equation}\label{eq:minors}
 D_{ij}=u_i v_j-u_j v_i,\qquad
 P_{ij}=\frac{D_{ij}}{\xi_j-\xi_i},\qquad
 Q=Q(u,v)=\prod_{i<j}P_{ij},\qquad F(z)=\Nrm(zu+v).
\end{equation}
In power-basis coordinates, each coefficient of $D_{ij}$ is a
difference $\xi_i^a\xi_j^b-\xi_i^b\xi_j^a$, divisible as a polynomial
by $\xi_j-\xi_i$. Thus $P_{ij}$ has algebraic integer coefficients.
It is unchanged when $i,j$ are interchanged. Galois automorphisms
permute the factors of $Q$, so $Q$ has rational integer coefficients
as a polynomial in the $2d$ coordinates.
Assume $Q\ne0$. Then $u\ne0$ and the $-v_i/u_i$ are distinct. The
polynomial of degree at most $d-1$ interpolating $Q\xi_i$ at these
arguments is
\begin{equation}\label{eq:interp}
 C(z)=Q\sum_i \xi_i u_i^{d-1}
        \frac{\prod_{l\ne i}(u_lz+v_l)}{\prod_{l\ne i}D_{il}} .
\end{equation}
In fact $C\in\Z[z]$. In the power basis, form the matrix with columns
$u^{d-1-i}(-v)^i$ for $0\le i<d$. Call this integral matrix $V$.
Its determinant is the quotient of two Vandermonde determinants,
with row factors $u_i^{d-1}$ in the numerator. Explicitly,
\[
 \det V=\frac{\prod_i u_i^{d-1}\prod_{i<j}(-v_j/u_j+v_i/u_i)}
                 {\prod_{i<j}(\xi_j-\xi_i)}
       =(-1)^s Q.
\]
If $\mathbf c$ is the coefficient vector of $C$ in ascending order,
the interpolation conditions are the rows of
$V\mathbf c=Q[\xi u^{d-1}]$ after left multiplication by the
invertible embedding matrix $(\xi_i^j)_{1\le i\le d,\,0\le j<d}$.
Here brackets denote power-basis coordinates. Hence
$\mathbf c=(-1)^s\operatorname{adj}(V)[\xi u^{d-1}]$.
In particular, for $|u|,|v|\ll H$ all coefficients are $O_f(H^{2s})$.

Suppose $t\alpha=ju+kv$ for $0\ne t\in\OO$ and integers $j,k$ with
$k>0$. For fixed $u,v,k,t$ put
\begin{equation}\label{eq:phase}
 \begin{aligned}
 p_j&=\frac{\Nrm(ju+kv)}{m\Nrm(t)},&
 M&=k^{d-1}|Q|,\\
 A_j&=k^{d-1}C(j/k),&
 \Phi_j&=-\frac{\operatorname{sgn}(Q) A_j\overline{p_j}}{M}\pmod1 .
 \end{aligned}
\end{equation}
Here $\Phi_j$ is defined for integral $p_j$ prime to $M$, with the
bar denoting inversion modulo $M$. At a generator \eqref{eq:gen} we
have $p_j=p$. When $p\nmid M$, $u$ is nonzero modulo $\mathfrak p$,
for otherwise $v$ vanishes there too. At a place of the splitting
field over $\mathfrak p$, all the minors involving the given embedding
would then vanish modulo that place. Since $p\nmid\disc(f)$, their
denominators are units, forcing $p\mid Q$. Now
$j/k\equiv-v/u\bmod\mathfrak p$. Reducing the integral identity
$u^{d-1}C(-v/u)=Q\xi u^{d-1}$ and cancelling the unit $u^{d-1}$
gives $\operatorname{sgn}(Q)A_j\equiv Mr\bmod p$.
Reducing the integer $(Mr-\operatorname{sgn}(Q)A_j)/p$ modulo $M$ gives
\begin{equation}\label{eq:close}
 \|r/p-\Phi_j\|_{\T}\le\frac{|A_j|}{pM}.
\end{equation}

\begin{lemma}\label{lem:pole}
Suppose $\ell\parallel Q$ and $\ell\nmid\disc(f)\Nrm(u)$. For some
$a\in\F_\ell^\times$ and $\beta\in\F_\ell$ one has
\[
  C(z)/F(z)=a/(z-\beta)\qquad\text{in }\F_\ell(z).
\]
In particular, when $\ell\nmid km\Nrm(t)n$, the local factor modulo
$\ell$ of $\e(n\Phi_j)$ is $\e_\ell(a'\overline{j-k\beta})$
for some $a'\ne0$ modulo $\ell$. Here the local factor is
evaluated wherever $p_j$ is an $\ell$-adic unit, independently
of the tests at the other primes of $M$.
\end{lemma}
\begin{proof}
Reduce at a prime of the splitting field above $\ell$.
Since $\ell\nmid\disc(f)$ the extension is unramified there and
all $\xi_j-\xi_i$ for $i\ne j$ are units. Also all $u_i$ are units.
Thus $\ell\parallel Q$ gives exactly one pair of coincident ratios
$-v_i/u_i$ modulo this prime, say the first two. Write $\beta$ for
their common value. Divide \eqref{eq:interp} by $F$. All but the first
two terms vanish upon reduction, and the coefficient of $(z-\beta)^{-1}$
is the reduction of
\[
 \frac Q{D_{12}}
 \left(\frac{\xi_1 u_1^{d-2}}{\prod_{l\ge3}D_{1l}}
       -\frac{\xi_2 u_2^{d-2}}{\prod_{l\ge3}D_{2l}}\right).
\]
This is a unit because $D_{1l}/u_1=D_{2l}/u_2$ after reduction and
$\xi_1-\xi_2$ remains nonzero. The unique pole and its coefficient
are fixed by Frobenius. For the last claim, $\ell\parallel M$ and
$p_j=k^d F(j/k)/(m\Nrm(t))$. Hence, in $\F_\ell$ wherever $p_j$
is a unit,
\[
 A_j/p_j=\frac{m\Nrm(t)}k\,\frac{C(j/k)}{F(j/k)}
         =\frac{m\Nrm(t)a}{j-k\beta}.
\]
The Chinese remainder theorem gives the coefficient
$a'=-\operatorname{sgn}(Q)\,n m\Nrm(t)a\,\overline{M/\ell}$,
with the inverse taken modulo $\ell$.
\end{proof}

\section{Planes with smooth norms}\label{sec:planes}
The local description in Lemma~\ref{lem:pole} will be useful if $Q$
has many prime divisors occurring exactly once and no large prime
divisor. We first arrange the size of the prime divisors in exterior
coordinates, then deal with multiplicities when passing to bases.
Write $P^+(n)$ for the largest prime divisor of $|n|$, with
$P^+(\pm1)=1$, and put
\[
 U_2(n)=\prod_{\substack{\ell^e\parallel n\\e\ge2}}\ell^e
 \qquad(n\ne0).
\]

\subsection{The algebra of pairs}
Let $E$ be the \'etale $\Q$-algebra of Galois-equivariant functions on
the unordered pairs of roots of $f$ with values in the splitting field.
It is the product, over the orbits of pairs, of the fixed fields of
their stabilizers. Its dimension is $s=\binom d2$. Write $\OO_E$ for
the product of the rings of integers. The map
\begin{equation}\label{eq:wedge}
 \mathcal P:\bigwedge\nolimits^2_{\Q}K\longrightarrow E,\qquad
 u\wedge v\longmapsto(P_{ij}(u,v))_{i<j}
\end{equation}
is an isomorphism. Over the splitting field it is the exterior square of
the embedding matrix followed by an invertible diagonal change. Its
norm on $u\wedge v$ is $Q(u,v)$. A nonzero element $\gamma\in E$ has
decomposable inverse image if and only if the alternating matrix with
entries $(\xi_j-\xi_i)\gamma_{ij}$ has rank two. Indeed rank is unchanged
under a change of basis, and in rational coordinates one can eliminate
using a nonzero minor to write a rank-two bivector as a rational wedge.

\begin{proposition}\label{prop:wedges}
For each fixed $\nu>0$ and all large $Z$ there are at least $Z^{d-o(1)}$
distinct $\gamma\in\OO_E$ with decomposable inverse image and
\[
 |\gamma_{ij}|\asymp Z\quad(i<j),\qquad
 P^+(\Nrm_{E/\Q}\gamma)\le Z^\nu.
\]
\end{proposition}

\begin{proof}[Proof in degree three]
Here $s=3$, and every nonzero bivector is decomposable. Fix an integer
$\kappa_0>3/\nu$ and multiply $\kappa_0$ elements of $\OO_E$, each
chosen independently in $Z^{1/\kappa_0}$ times a small fixed box about
$1$ in $E\otimes_\Q\R$. Each input has absolute norm $O(Z^{3/\kappa_0})$
and every coordinate of the product has modulus $\asymp Z$. Lattice
counting gives $\asymp Z^3$ tuples. For a fixed product, each input
ideal divides the product ideal componentwise, giving $Z^{o(1)}$
choices by \sref{sec:interp}. There are only $O(1)$ generators of
each ideal in the prescribed box. Indeed, all conjugates have
modulus $\asymp Z^{1/\kappa_0}$, so the ratio of two generators is a
unit with all conjugates bounded by a fixed constant. Since $\kappa_0$
is fixed, each product thus occurs at most $Z^{o(1)}$ times.
\end{proof}

In degree four, the six coordinates are constrained by one Pl\"ucker
relation. Appendix~\ref{sec:quartic} proves the proposition by converting
that relation into a trace pairing. The following passage from bivectors
to bounded bases is the same in both degrees.

\subsection{Selecting integral bases}
\begin{lemma}\label{lem:family}
For all sufficiently large $H$ there is a family $\W$ of
$H^{2d-o(1)}$ distinct ordered pairs $u,v\in m\OO$ with
$|u|,|v|\ll H$ such that, uniformly for $q=|Q(u,v)|$,
\begin{equation}\label{eq:family}
 q=H^{2s+o(1)},\quad P^+(q)\le H^{1/10},\quad
 U_2(q)=H^{o(1)},\quad \gcd(q,|\Nrm(u)|)=H^{o(1)}.
\end{equation}
The value of $U_2(q)$ is common to the whole family.
\end{lemma}

\begin{proof}
Fix a small $\kappa>0$ and take $Z=H^{2-\kappa}$, $\nu=1/25$ in
Proposition~\ref{prop:wedges}. Multiply each inverse image by a fixed
positive integer $c_1$ clearing the denominators of
$\mathcal P^{-1}(\OO_E)$ in the exterior power of $\OO$.
Divide the resulting bivector by its coordinate gcd $g$.
Up to sign the resulting primitive wedge is the wedge of a basis
of the saturated lattice of its rational plane in $\Z^d$. Indeed,
a basis of this lattice extends to a basis of $\Z^d$.
The plane has covolume $\asymp Z/g$, by norm equivalence.

For $1\le V_1\ll\sqrt V$, the number of these saturated plane lattices
of covolume at most $V$ and first minimum in $[V_1,2V_1)$ is
$O(V^{d-1}V_1^2)$. There are $O(V_1^d)$ choices of a shortest vector,
using Euclidean length here. It is primitive in the lattice and
therefore extends to a basis. Reducing the second vector along it
leaves a cylinder of parallel length $O(V_1)$ and perpendicular radius
$O(V/V_1)$. Enlarging this cylinder by a fixed amount to count integer
points gives $O(V_1(V/V_1)^{d-1})$ choices. The first minimum is
$O(\sqrt V)$ by the planar lattice bound, so summing dyadically in
$V_1$ gives $O(V^d)$ lattices.

Each oriented plane and $g$ determine the initial bivector. Thus
$g>H^\kappa$ costs $O(Z^d H^{-(d-1)\kappa})$ choices.
A reduced second vector of length $>H$ forces $V_1\ll Z/(gH)$, since
a shortest vector has length $O(\sqrt Z)=o(H)$. The preceding bound
summed over $g$ then costs
\[
 \ll\sum_{g\ge1}(Z/g)^{d-1}(Z/(gH))^2
 \ll Z^{d+1}/H^2=Z^d H^{-\kappa}.
\]
Both errors save a fixed power of $H$. Each surviving oriented plane accounts for at most
$H^\kappa$ initial vectors, giving at least
$H^{2d-(d+1)\kappa-o(1)}$ distinct bases. Before multiplying the bases
by $m$, their $q$ satisfy
\[
 q=(c_1/g)^s|\Nrm_{E/\Q}\gamma|\gg H^{2s-2s\kappa},
 \qquad P^+(q)\le H^{1/10}.
\]

\lead{Removing repeated and common factors}
As a polynomial in the $2d$ coordinates of $u,v$, $Q$ is squarefree
and coprime to $\Nrm(u)$. Over the splitting field its factors are
distinct irreducible two-by-two minors, none dividing $\prod_i u_i$.
Since $Q(1,\xi)=1$, a unimodular change with first axis $(1,\xi)$
makes $Q$ monic of degree $k_0=2s$ in one variable $X$. Write the
other coordinates as $y$, the transformed polynomial as $F(X,y)$ and
the transformed norm of $u$ as $U(X,y)$. The polynomial
\[
 \Delta(y)=\disc_X(F)\Res_X(F,U)
\]
is nonzero. For a nonzero value of $F$ retain the full power of
each $\ell\le H^{1/10}$ dividing $F$ if $\ell\mid\Delta(y)$ or
$\ell^2\mid F$. Call their product $D_*$.

We claim that for fixed $0<\tau<1/4$ only
$O(H^{2d-\tau/(8k_0)})$ points in the box have $D_*>H^\tau$.
For $\ell\le H^{1/10}$ and $j\ge1$ define $\nu_*(\ell^j)$ as the
proportion of classes $(X,y)$ modulo $\ell^{\max(2,j)}$ satisfying
\[
 \ell^j\mid F(X,y),\qquad
 \ell\mid\Delta(y)\ \text{or}\ \ell^2\mid F(X,y).
\]
These tests include the zero classes. For any nonzero value of $F$
they are equivalent to $\ell^j\mid D_*$. We have
\[
 \nu_*(\ell^j)\ll\min(\ell^{-2},\ell^{-j/k_0}).
\]
For the first estimate, the fraction of $y$ with $\Delta(y)=0\bmod\ell$
is $O(1/\ell)$, and monicity bounds the fraction of roots in $X$
by $k_0/\ell$. On the other fibers simple lifting gives $O(1/\ell^2)$.
Finitely many exceptional primes are covered by increasing the constant.
For the second estimate, fix a lift of $y$ and factor $F$ over
$\overline{\Q}_\ell$. At least one root is within $\ell^{-j/k_0}$
of $X$ in the $\ell$-adic metric, giving at most one class modulo
$\ell^{\lceil j/k_0\rceil}$ per root.

Extend $\nu_*$ multiplicatively, with zero local terms for larger primes.
For $\omega_*=1/(8k_0)$ the local series satisfies
\[
 \sum_{j\ge1}\ell^{\omega_* j}\nu_*(\ell^j)
 \ll \ell^{-2+2k_0\omega_*}+\sum_{j>2k_0}\ell^{-7j/(8k_0)}
 \ll \ell^{-7/4}.
\]
Taking the product gives $\sum_r r^{\omega_*}\nu_*(r)\ll1$ uniformly in $H$. If $D_*>H^\tau$,
multiplying one prime at a time gives a divisor $r$ with
$H^\tau<r\le H^{\tau+1/10}$. The tests are determined modulo $r^2<H$,
so the box contains $O(H^{2d}\nu_*(r))$ points for each $r$.
Summation proves the claim.

For the smooth values under consideration, $D_*$ contains both
$U_2(q)$ and $\gcd(q,|\Nrm(u)|)$ as divisors, the latter by the
resultant condition. Put $\kappa=\tau/(16k_0(d+1))$. For all
sufficiently large $H$ the preceding construction supplies at least
$H^{2d-(d+2)\kappa}$ bases before removing the exceptional set,
by bounding the loss in the $o(1)$ exponent by $\kappa$. The discarded
count is $O(H^{2d-2(d+1)\kappa})$, so at least half the bases remain.

Multiplying both vectors by $m$ multiplies $q$ by $|m|^{2s}$ and
$|\Nrm(u)|$ by $|m|^d$. Hence the gcd increases by a factor of at
most $|m|^{2s}$, as $2s\ge d$. The factor for $U_2$ is at most
$C_m=|m|^{2s}\rad(|m|)$, allowing for each prime dividing $m$ that
previously occurred just once. Thus $1\le U_2(q)\le C_mH^\tau$ after
scaling. Retaining a most frequent integer value costs a factor
at most $C_mH^\tau$. For all sufficiently large $H$ we now have
\[
 \#\W\ge H^{2d-2\tau},\qquad
 H^{2s-2\tau}\le q\le H^{2s+2\tau},\qquad
 \max\{U_2(q),\gcd(q,|\Nrm(u)|)\}\le H^{2\tau}.
\]
Indeed $(d+2)\kappa<\tau$ and $2s\kappa<\tau$, leaving room to
absorb the fixed constants. The bound $P^+(q)\le H^{1/10}$ still
holds once $H^{1/10}\ge|m|$.

Take $\tau_i=2^{-i-3}$ for $i\ge1$ and strictly increasing integer
thresholds $H_i$ beyond which all the preceding bounds hold with
$\tau=\tau_i$. For $H_i\le H<H_{i+1}$ use that choice to select
one family $\W$. The geometric bounds $|u|,|v|\ll H$ are independent
of $i$. A single rate $2\tau_i\to0$ now bounds all exponent losses
uniformly throughout this family, including the loss in its size.
The thresholds can be computed from the fixed-power estimates and
the effective divisor bounds, as detailed at the end of
\sref{sec:sieve}. Thus any prescribed positive loss can be reached
before comparing \eqref{eq:family} with fixed powers in later sections.
\end{proof}

Define $h_0=\prod_{\ell\mid U_2(q),\,\ell\notin S}\ell=H^{o(1)}$.
For $\ell\notin S$, the algebra $\OO/\ell\OO$ is a product of finite fields.
If $u,v$ vanish in one common component, choose an embedding
of that residue field into $\overline{\F}_\ell$. At a place of the
splitting field inducing this reduction, the $d-1$ minors involving
the corresponding root all vanish modulo the place. Since
$\ell\nmid\disc(f)$, the extension is unramified and all
$\xi_j-\xi_i$ with $j\ne i$ are units there. Thus each of those
$d-1$ divided minors contributes at least one to the valuation
normalized by $v(\ell)=1$. Consequently
\begin{equation}\label{eq:hzero}
 \ell\notin S,\quad u,v\text{ vanish in a common component modulo }\ell
 \quad\Longrightarrow\quad \ell^{d-1}\mid Q,\quad \ell\mid h_0 .
\end{equation}

\section{Representations of prime generators}\label{sec:average}
A direct count using only the proportion of selected pairs in their
box would lose a factor $H^{o(1)}$, which could be larger than the
logarithm saved by the sieve. We instead average the number of
representations of $t\alpha$ and keep its normalization in both bounds.

Fix $0<\beta_0<10^{-6}$, to be chosen in \sref{sec:sieve}. With
$B=P^{1/d}$, put
\begin{equation}\label{eq:scales}
 J=B^{1/(9/4-\beta_0)},\quad H=J^{5/4},\quad T=J^{\beta_0},
 \quad X_0=HJ=BT,\quad R=T^{1/10}.
\end{equation}
Take $\W$ from Lemma~\ref{lem:family} and write $W=\#\W$.
Thus $P^+(q)\le J^{1/8}$. We also need control of the prime powers
dividing the second coefficient $k$ in $ju+kv$. Let $\mathcal H$
consist of products of twelve distinct primes in $(J^{0.080},J^{0.081}]$
and use the slopes
\[
 \mathcal L=\{(j,k)\in\Z^2:J<j,k\le2J,\ (j,k)=1,\
                         h\mid k\text{ for some }h\in\mathcal H\}.
\]
For a permitted $k$ the expression $k=hl$ is unique since $J^{0.028}\le J/h\le J^{0.040}$
and $l\le2J^{0.040}$. Every prime power in $k$ is at most $J^{0.081}$.
Moreover $\sum_{h\in\mathcal H}1/h\asymp1$ by the prime harmonic sum.
Indeed the sum of reciprocals of the individual primes tends to
$\log(0.081/0.080)>0$, and the terms with a repeated prime in its
twelfth power contribute $o(1)$. For effectivity, the identity
\[
 \log(\lfloor x\rfloor !)=
 \sum_{p^j\le x}\lfloor x/p^j\rfloor\log p
\]
and Chebyshev's bound give $\sum_{p\le x}(\log p)/p=\log x+O(1)$
by Stirling's formula. The rounding error for $j=1$ and the total
contribution for $j\ge2$ are each $O(x)$. Partial summation over
the stated prime interval gives the limit above with error
$O(1/\log J)$.

For $\beta\in\OO$ define the representation count $G$ and its
normalizing factor $\mathcal R$ by
\[
 G(\beta)=\sum_{(u,v)\in\W}\ \sum_{(j,k)\in\mathcal L}
        \ind_{\beta=ju+kv},\qquad
 \mathcal R=\frac{WJ^2}{X_0^d}.
\]
We have $G(0)=0$ since $Q\ne0$. For each fixed slope the solutions
in each pair of coordinates of $u,v$ are spaced by the vector
$(k,-j)$. Hence
\begin{equation}\label{eq:point}
 \|G\|_\infty\ll J^2(H/J)^d=\mathcal R B^{o(1)}.
\end{equation}
For $\alpha\ne0$ let $M_\alpha$ be the integral matrix of multiplication
by $\alpha$, let $\alpha^\#=\Nrm(\alpha)/\alpha\in\OO$ and let
$g_\alpha$ be the positive gcd of the coordinates of $\alpha^\#$.
Call $\alpha\in\OO$ admissible if
\begin{align}
 &|\alpha|\le CB,\qquad P<\Nrm(\alpha)/m\le2P,\qquad g_\alpha\mid m,
         \label{eq:admone}\\
 &v_\ell(\Nrm(\alpha))=v_\ell(m)\quad(\ell\in S),\qquad
                  (\Nrm(\alpha),h_0)=1. \label{eq:admtwo}
\end{align}
The content condition makes the cokernel of $M_\alpha$ cyclic at
primes outside $S$ that divide the norm. The coprimality with $h_0$
will ensure that the corresponding characters are nontrivial on the
chosen planes. All generators in \eqref{eq:gen} are admissible for large $P$.
Indeed $\alpha\alpha^\#=\Nrm(\alpha)$ implies $g_\alpha\mid mp$,
while $g_\alpha\ll B^{d-1}<p$. Thus $g_\alpha\mid m$. Also
$p>\max S$ and $p>h_0$ for large $P$, and $(m,h_0)=1$.

\begin{proposition}\label{prop:average}
There is a fixed nonnegative $\varphi\in C_c^\infty(\R^d)$ such
that, apart from $O(B^{d+o(1)}R^{-1/4})$ admissible $\alpha$,
\begin{align}
 \mathcal A(\alpha)&:=T^{-d}\sum_{t\in\OO}\varphi(t/T)G(t\alpha)
 \ll \mathcal R\sum_{\substack{r\le R\\r\mid\Nrm(\alpha)}}\frac1r,
          \label{eq:avgup}\\
 \mathcal A(\alpha)&\gg\mathcal R\qquad
                 \text{if }\Nrm(\alpha)=mp\text{ with }p\text{ prime}.
          \label{eq:avglow}
\end{align}
In particular, the number of exceptions is $O(B^{d-\eta})$ for
some $\eta>0$, since $R^{-1/4}=J^{-\beta_0/40}$.
\end{proposition}

\subsection{Frequencies away from rationals}

We prove Proposition~\ref{prop:average}. Use the Fourier kernel
$\e(-x\cdot\theta)$ and write $\|\theta\|$ for distance to $\Z^d$ in the
maximum norm. Remove from $\T^d$ the boxes of radius $R/X_0$ about rational
vectors of least denominator at most $R$. They are disjoint since distinct
centers are separated by at least $R^{-2}$. On the complement $\mathfrak n$
we claim that
\begin{equation}\label{avg:minor}
 \int_{\mathfrak n}|\widehat G(\theta)|^2\,d\theta
 \ll H^{4d}J^4 X_0^{-d}R^{-1/2}.
\end{equation}

Choose a nonnegative Schwartz function $\Upsilon$ with compactly supported
Fourier transform such that $\Upsilon\ge1$ on the box containing
$(u/H,v/H)$ for $(u,v)\in\mathcal W$. One can dilate and rescale the
squared modulus of a band-limited Schwartz function nonzero at the origin.
By duality and Cauchy--Schwarz over $\mathcal W$, using $W\ll H^{2d}$,
it suffices to show that for $a\in L^2(\mathfrak n)$,
\begin{multline*}
 \sum_{u,v\in\Z^d}\Upsilon(u/H,v/H)
 \left|\sum_{(j,k)\in\mathcal L}\int_{\mathfrak n}
 a(\theta)\e((ju+kv)\cdot\theta)\,d\theta\right|^2\\
 \ll H^{2d}J^4 X_0^{-d}R^{-1/2}\|a\|_2^2.
\end{multline*}
Expand the square and apply Poisson summation in $u,v$. The kernel
for one pair of slopes is
\[
 H^{2d}\sum_{\lambda,\mu\in\Z^d}\widehat\Upsilon
 \big(H(\lambda-j\theta+j'\theta'),H(\mu-k\theta+k'\theta')\big).
\]
For large $H$ at most one pair of lattice points can contribute,
by compact support. This kernel is $O(H^{2d})$ and vanishes unless
\[
 \|j\theta-j'\theta'\|,\quad \|k\theta-k'\theta'\|\ll H^{-1}.
\]
For fixed $\theta$ and slopes the possible $\theta'$ have volume
$O(X_0^{-d})$. Indeed, if $z$ is the difference of two possible values
in one coordinate, the nearest integers $a_1,a_2$ to $j'z,k'z$ satisfy
$|k'a_1-j'a_2|\ll J/H=o(1)$. Thus $(a_1,a_2)$ is an integral multiple
of $(j',k')$ by coprimality, giving $\|z\|\ll X_0^{-1}$.

Fix $\theta\in\mathfrak n$ and the first slope. The determinant
$\Delta_0=jk'-kj'$ satisfies $|\Delta_0|\le 4J^2$ and
$\|\Delta_0\theta\|\le\delta_0=C_0J/H$ for a fixed $C_0$. Each $\Delta_0$ allows
$O(1)$ second slopes since the solutions differ by multiples of $(j,k)$.
If there were more than $J^2R^{-1/2}$ such integers, two would have
positive difference $r\ll\sqrt R$. Write $\theta=\mathbf a/r+z$ with
$\mathbf a\in\Z^d$ and $r|z|\le 2\delta_0$. We have $r\le R$ for large $J$, so $z\ne0$
since $\theta\in\mathfrak n$. Group the determinants modulo
$r$ and use a coordinate where $|z|$ is attained. Within each class,
after subtracting integers, that coordinate of $\Delta_0\theta$ varies in steps
of size $r|z|$ across $O(1+J^2|z|)$ unit intervals. Each contains
$O(1+\delta_0/(r|z|))$ hits. Hence the total is
\[
 \ll r+rJ^2|z|+\delta_0/|z|+J^2\delta_0.
\]
Since $r|z|\le2\delta_0$ and $\delta_0=o(R^{-1/2})$, all but
the third term are $o(J^2R^{-1/2})$. The supposed excess implies
$|z|\ll\sqrt R\,\delta_0/J^2<R/X_0$, contradicting
$\theta\in\mathfrak n$. Thus there are $O(J^2R^{-1/2})$ choices
of second slope. Summing over the $O(J^2)$ first slopes and using
the volume bound gives an absolute row integral at most
$O(H^{2d}J^4X_0^{-d}R^{-1/2})$ for the summed kernel. Symmetry gives
the same column bound. The inequality
$2|a(\theta)a(\theta')|\le |a(\theta)|^2+|a(\theta')|^2$
finishes the dual estimate, hence \eqref{avg:minor}.

Let $G_{\mathfrak n}$ be the inverse transform restricted to $\mathfrak n$.
Fix a smooth compactly supported $\varphi$ independently of
$\alpha$ and the scales, as specified below. A nonzero $\beta=t\alpha$
in the sum has $|\beta|\ll X_0$ and at most $B^{o(1)}$ such factorizations.
Indeed $t$ divides $\beta$, and $\alpha$ is then determined.
The divisor bound in \sref{sec:interp} applies since
$|\Nrm(\beta)|\ll X_0^d$ and all conjugates of $t$ are $O_f(T)$.
The $O(T^d)$ terms in the $t$-sum leave a
factor $T^{-d}$ after squaring the normalization and applying
Cauchy--Schwarz. Thus by the multiplicity bound,
Parseval and \eqref{avg:minor},
\begin{multline*}
 \sum_{\alpha\ \mathrm{admissible}}
 \left|T^{-d}\sum_{t\ne0}\varphi(t/T)G_{\mathfrak n}(t\alpha)\right|^2\\
 \ll T^{-d}B^{o(1)}H^{4d}J^4X_0^{-d}R^{-1/2}
 \ll B^{d+o(1)}\mathcal R^2R^{-1/2}.
\end{multline*}
The $t=0$ term is $O(T^{-d}\mathcal R R^{2d+1})$ since $G(0)=0$,
$|\widehat G|\ll WJ^2$ and the removed volume is $O(R^{2d+1}X_0^{-d})$.
Thus the entire contribution is $o(\mathcal R)$ outside
$O(B^{d+o(1)}R^{-1/4})$ exceptions, by taking the threshold
$\mathcal R R^{-1/8}$.

\subsection{Rational frequencies and primitive slopes}

The matrices $M_\alpha/B$ and their inverses are uniformly bounded by
admissibility, since $|\det M_\alpha|=|\Nrm(\alpha)|\asymp B^d$.
Take $\varphi\ge0$ equal to one on a sufficiently large fixed box.
The image of $\varphi(x)\,dx$ under $M_\alpha/B$ then has a smooth
density $K_\alpha$ with uniformly bounded derivatives and
$K_\alpha((s_1u+s_2v)/H)\asymp1$ for $1\le s_1,s_2\le2$.
Write $\operatorname{ord}(\theta_0)$ for the least positive $r$
such that $r\theta_0=0$ in $\T^d$. At a center $\theta_0$ of order
$r\le R$, Poisson summation gives
\[
 T^{-d}\sum_{t\in\OO}\varphi(t/T)\e(t\alpha\cdot(\theta_0+z))
 =\sum_{n\in\Z^d}\widehat\varphi
 \bigl(T(n-M_\alpha^{\mathsf T}(\theta_0+z))\bigr).
\]
Every $n\in\Z^d$ distinct from $M_\alpha^{\mathsf T}\theta_0$ has
$|n-M_\alpha^{\mathsf T}\theta_0|\ge1/r$, while $|M_\alpha^{\mathsf T}z|\ll R/T=o(1/R)$.
The sum over these $n$ is $O_A((T/R)^{-A})$ for every $A>0$ by
Schwartz decay, summing in unit shells beyond distance two.
Multiplying by $WJ^2$ and the total box volume bounds the resulting
error by $O_A(\mathcal R R^{2d+1}(T/R)^{-A})$.

If $M_\alpha^{\mathsf T}\theta_0$ is integral, the surviving term is
$\widehat K_\alpha(-X_0z)$. Extending its integral to $\R^d$ costs
$O_A(\mathcal R R^{-A})$ per center by the change of variable
$z\mapsto X_0z$ and uniform rapid decay. There are $O(R^{d+1})$
centers. Fourier inversion now gives, off the exceptional set,
\begin{multline}\label{avg:major}
 \mathcal A(\alpha)=
 X_0^{-d}\!\sum_{\substack{\theta_0\in\T^d,\ \operatorname{ord}(\theta_0)\le R\\
                 M_\alpha^{\mathsf T}\theta_0\in\Z^d}}
 \sum_{(u,v)\in\mathcal W}\sum_{(j,k)\in\mathcal L}\\
 {}\times K_\alpha\!\left(\frac{ju+kv}{X_0}\right)
 \e(-\theta_0\cdot(ju+kv))+o(\mathcal R).
\end{multline}
Every surviving denominator divides $\Nrm(\alpha)$ by the adjugate identity.

For fixed $u,v,\theta_0$ let $C_r=C_r(\theta_0;u,v)$ be the mean of the displayed
character over pairs modulo $r$ with $(j,k,r)=1$. Write
$V(s_1,s_2)=K_\alpha((s_1u+s_2v)/H)$ and $I_V=\int_{[1,2]^2}V\asymp1$.
The slope sum in \eqref{avg:major} is
\begin{equation}\label{avg:slopes}
 J^2 I_V C_r
 \sum_{h\in\mathcal H}\frac1h\prod_{\ell\mid h}(1-\ell^{-1})
 \prod_{\ell\nmid h}(1-\ell^{-2})+O(J^{2-0.005}).
\end{equation}
Indeed, write $k=hl$ and $J_h=J/h$, so $J_h<l\le2J_h$.
Every prime of $h$ exceeds $J^{0.080}$, whereas $r\le R<J^{0.080}$
and $l\le 2J^{0.040}<J^{0.080}$ for large $J$. Thus $(h,rl)=1$.
The condition $(j,l,r)=1$ is exactly the part of $(j,k)=1$ at
primes dividing $r$. Moreover $(j,l)\mapsto(j,hl)$ permutes the
primitive residue pairs modulo $r$, so the character mean on those
pairs is $C_r$. Impose $(j,l,r)=1$ and account for the other primes
by inserting
\[
 \sum_{b\mid(j,h)}\mu(b)
 \sum_{\substack{a\mid(j,l)\\(a,rh)=1}}\mu(a).
\]
For fixed $h$ the terms $a>J^{0.01}$ cost
$\ll JJ_h\sum_{a>J^{0.01}}a^{-2}\ll JJ_hJ^{-0.01}$, since
$a\le2J_h$ whenever $a\mid l$ and $h$ has at most $2^{12}$ divisors.
For smaller $a$, on each allowed residue pair modulo $r$ the steps
in $j,l$ are $b a r$ and $ar$, respectively, by pairwise coprimality of
$a,b,r$. The weight is $V(j/J,l/J_h)$, with $V$ uniformly
bounded in $C^1$. Thus the sum in each class has main term
$JJ_h I_V/(ba^2r^2)$ times its character and error
$O(1+J/(b a r)+J_h/(ar))$ by the rectangular Riemann sum estimate.
There are $r^2\prod_{\ell\mid r}(1-\ell^{-2})$ primitive pairs.
Summing over them gives, before the M\"obius factors,
\[
 \frac{JJ_h}{ba^2}I_V C_r\prod_{\ell\mid r}(1-\ell^{-2})
 +O\bigl(r^2+rJ/(ba)+rJ_h/a\bigr).
\]
The accumulated error for $a\le J^{0.01}$ is
$\ll r^2J^{0.01}+r(J+J_h)\log J\ll JJ_hJ^{-0.005}$ for each $h$,
since $J_h\ge J^{0.028}$ and $r\le J^{0.000001}$. Extending the main
$a$-sum to infinity costs $O(JJ_hJ^{-0.01})$ and gives
$\prod_{\ell\nmid rh}(1-\ell^{-2})$. The $b$-sum contributes
$\prod_{\ell\mid h}(1-\ell^{-1})$. Together these factors yield
\eqref{avg:slopes}, using $\sum_h1/h\asymp1$. Its main coefficient
of $J^2C_r$ is bounded above and below by positive constants.
In particular, taking $V=1$ and $r=1$ gives $\#\mathcal L\asymp J^2$. The errors
over all centers in \eqref{avg:major} total
$O(\mathcal R R^{d+1}J^{-0.005})=o(\mathcal R)$.

If $\Nrm(\alpha)=mp$ with $p$ prime, then $p>R$ and every surviving
$r$ divides $m$. Since $m$ divides both $u$ and $v$, all the characters
are trivial. The contribution from $\theta_0=0$ alone gives \eqref{eq:avglow}.

For \eqref{eq:avgup}, factor $C_r$ by the Chinese remainder theorem.
Write $r=r_S r'$ where $r_S$ is supported on $S$ and $r'$ is
prime to $S$. By \eqref{eq:admtwo} and $r\mid\Nrm(\alpha)$,
we have $r_S\mid |m|$. There are at most $r_S^d$ possible
$S$-components of $\theta_0$, since each lies in
$(r_S^{-1}\Z/\Z)^d$. Their characters on $ju+kv$ are trivial
as $u,v\in m\OO$. Summing over $r_S\mid |m|$ therefore costs
at most $\sum_{b\mid |m|}b^d=O_f(1)$. If $\ell^e\parallel r$ with $\ell\notin S$, then
$M_\alpha$ has rank $d-1$ modulo $\ell$. Indeed its determinant vanishes
there and its adjugate, multiplication by $\alpha^\#$, is nonzero since
$g_\alpha\mid m$. Its $\ell$-primary cokernel is cyclic by Smith normal
form, giving at most $\phi(\ell^e)$ annihilating characters of exact
order $\ell^e$. In the finite \'etale algebra $\OO/\ell\OO$, the image
of multiplication by $\alpha$ misses exactly one degree-one component.
The primitive numerator of each such character reduces to a nonzero
multiple of projection onto that component. Its coefficients on $u,v$
cannot both vanish modulo $\ell$ by \eqref{eq:hzero} and
$(\Nrm(\alpha),h_0)=1$.
The complete character sum on pairs modulo $\ell^e$ is therefore zero.
On the excluded pairs $(\ell j',\ell k')$ the sum is again zero for
$e>1$, by orthogonality modulo $\ell^{e-1}$. For $e=1$ only $(0,0)$
is excluded. The respective primitive means are $0$ and $-1/(\ell^2-1)$.
Thus at conductor $\ell$ the sum of absolute values over the characters
is at most $(\ell-1)/(\ell^2-1)=1/(\ell+1)$.
Hence for each $r'$ the absolute means summed over the components
of exact order $r'$ are at most $1/r'$. Since $r'\le R$ and
$r'\mid\Nrm(\alpha)$, summation in \eqref{avg:major} gives
$\mathcal A(\alpha)\ll\mathcal R\sum_{r\le R,\,r\mid\Nrm(\alpha)}1/r$,
as required.\qed

\section{Cancellation on each line}\label{sec:cancel}
We apply the $q$-analogue of van der Corput differencing.
For applications to polynomial values see Heath-Brown
\cite[Theorem~2]{HBcubic} and Dartyge and Maynard \cite[Lemma~7.2]{DM}.
A shift by a factor of the modulus leaves the corresponding local
phase unchanged. Successive applications of Cauchy--Schwarz remove all but
a short product of primes, over which a complete sum estimate is
effective. We verify that a pole survives these differences even when
some of its translates coincide.

Put $Y=\lfloor T\rfloor$. Fix a pair $(u,v)\in\W$, a $k$ occurring
in $\mathcal L$ and $0\ne t\in\OO$ with $|t|\ll T$.
For $J<j\le2J$ use $p_j,M,A_j,\Phi_j$ from \eqref{eq:phase} and put
$\alpha=t^{-1}(ju+kv)$. At a prime generator $p=p_j$ all prime
divisors of $M$ are smaller than $p$. By the coefficient bound after
\eqref{eq:interp}, $|A_j|\ll J^{d-1}H^{2s}$. Hence
\begin{equation}\label{eq:error}
 \|r/p-\Phi_j\|_\T\ll B^{-d+o(1)}\le B^{-2}
\end{equation}
for large $B$, by \eqref{eq:close} and \eqref{eq:family}.

\begin{lemma}\label{lem:cancel}
Let $1\le b\le Y^2$, $1\le a\le Y$ and $0<|n|\le Y$ be integers.
Restrict $J<j\le2J$ by the conditions
\begin{align}
 &(j,k)=1,\quad \alpha\in\OO,\quad |\alpha|\le CB,\quad
       p_j\in\Z\cap(P,2P],\quad(p_j,M)=1, \label{eq:lineone}\\
 &\eqref{eq:admtwo}\text{ holds},\qquad b\mid\Nrm(\alpha),\qquad
                   a\mid g_\alpha . \label{eq:linetwo}
\end{align}
With $a_0=2^{-240}$ one has uniformly
\begin{equation}\label{eq:cancel}
 \left|\sum_{j\ \mathrm{restricted}}\e(n\Phi_j)\right|
       \ll T^{d+3}J^{1-a_0+o(1)} .
\end{equation}
\end{lemma}

\begin{proof}
Split $j$ into progressions $j=j_0+Lz$ with
\[
 L=|m\Nrm(t)|h_0ba\prod_{\ell\in S}\ell^{1+v_\ell(m)}
       \ll T^{d+3}J^{o(1)} .
\]
Since $t^\#\in\OO$ and $\Nrm(t)\mid L$, the step of $\alpha$ is
$Lut^\#/\Nrm(t)\in\OO$, so integrality is fixed on the progression.
On an integral progression this step is divisible by $L/|\Nrm(t)|$.
Both $\Nrm(\alpha)$ and the coordinates of $\alpha^\#$ are integral
polynomials in those of $\alpha$ by the determinant and adjugate
formulas. Thus all tests in \eqref{eq:linetwo} and divisibility of
$\Nrm(\alpha)$ by $m$ are fixed. In particular, on a retained
progression write $\alpha=\alpha_0+mwz$ with $w\in\OO$. Then
\[
 \Nrm(\alpha_0+mwz)\equiv\Nrm(\alpha_0)\equiv0\pmod{m\Z[z]},
 \qquad p_{j_0+Lz}=\Nrm(\alpha_0+mwz)/m\in\Z[z].
\]
The congruence holds coefficient by coefficient, even at primes
dividing $m\Nrm(t)$. Also $A_{j_0+Lz}\in\Z[z]$ by \eqref{eq:phase}.
The real inequalities cut out $O_d(1)$ intervals of length
$O(J/L)$ in $z$ since their degrees are bounded and $J<j\le2J$.
We use the weaker upper bound $O(J)$ on each interval and pay
for all $L$ progressions at the end.

For $\ell^v\parallel M$ put $M_\ell=M/\ell^v$. Define the local
factor to be zero if $\ell\mid p_j$ or $\ell\mid(j,k)$, and otherwise
to be
\[
 \e_{\ell^v}\!\left(-\operatorname{sgn}(Q)n A_j\,
                  \overline{M_\ell}\,\overline{p_j}\right),
\]
where the inverses are taken modulo $\ell^v$. This is a function
of $z\bmod\ell^v$ on the whole progression. By the Chinese remainder
theorem its product over $\ell\mid M$ gives the required phase with
both coprimality tests imposed, since every prime dividing $k$ divides $M$.

\lead{Separating the periods}
We have $M\le J^{19}$ for large $J$, using $s\le6$.
Every prime power in $M$ is at most $J^{0.34}$. In fact the contribution
from $k^{d-1}$ is at most $J^{0.243}$ at each prime, and at a common
prime the contribution from $q=|Q|$ is at most
$J^{0.081+o(1)}$ by \eqref{eq:family}. At primes outside $k$ the bound
follows from $P^+(q)\le J^{1/8}$ and $U_2(q)=J^{o(1)}$.

Call $\ell$ usable if $\ell\parallel q$, $\ell\notin S$ and
$\ell\nmid k\Nrm(t)Ln\Nrm(u)$. Their product exceeds $J^4$ because
$q\ge J^{7.5-o(1)}$, $(q,|\Nrm(u)|)U_2(q)=J^{o(1)}$ and
$|k\Nrm(t)Ln|\ll JT^{2d+4}J^{o(1)}$.
Multiply usable primes until the product $r_0$ first exceeds
$J^{0.4}$. Thus $J^{0.4}<r_0\le J^{0.525}$. Group the remaining prime
powers of $M$ by closing each group as soon as its product reaches
$J^{0.1}$ and allowing a final smaller group. This yields pairwise
coprime factors
\begin{equation}\label{eq:periods}
 M=r_0d_1\cdots d_{b'},\qquad d_i\le J^{0.44},\qquad 0\le b'\le200.
\end{equation}
At every prime of $r_0$, Lemma~\ref{lem:pole} and $\ell\nmid L$
give a translated reciprocal phase in $z$ with a nonzero coefficient
and at most $d$ deleted residues. Each other group supplies only a
bounded function of period $d_i$, of modulus at most one.

\lead{Removing the other factors}
For $|F_1|,|F_2|\le1$, $F_1$ of period $l$, an interval $I$ of length
$O(J)$ and $Kl\le J$, one has
\begin{equation}\label{eq:vdC}
 \left|\sum_{z\in I} F_1(z)F_2(z)\right|^2
 \ll\frac{J^2}{K}
   +J\max_{1\le i\le K}
    \left|\sum_{z\in I\cap(I-il)}
       F_2(z+il)\overline{F_2(z)}\right|.
\end{equation}
Indeed, periodicity and translation of the summation variable give
\[
 \sum_{z\in I}F_1(z)F_2(z)
 =\frac1K\sum_{z\in\Z} F_1(z)
        \sum_{i=1}^K\ind_I(z+il) F_2(z+il).
\]
The outer sum has $O(J)$ possible indices. Cauchy--Schwarz removes
$F_1$ using only $|F_1|\le1$, even where this factor vanishes.
Expanding the square, the equal shifts give $O(J^2/K)$ and the
others give the second term of \eqref{eq:vdC}.
Apply \eqref{eq:vdC} once for each $d_i$ with $K=\lfloor J^{0.0001}\rfloor$.
Each step removes the corresponding factor, since the differences of
the other factors still have their respective periods. If there are $b'$
steps, the shifts are $h_i=t_i d_i$ with $1\le t_i\le K$. Let $r_1$
be the product of primes of $r_0$ at most $200$ or dividing some $t_i$.
Then $r_1\ll K^{200}\le J^{0.02}$.

For $\ell\mid r_0/r_1$, at least one simple pole remains after the
$b'$ differences. To verify this even when translates coincide, encode
the partial fraction coefficients, up to a translation and a nonzero
scalar, by
\[
 \prod_{i=1}^{b'}(Z^{h_i}-1)
      \quad\text{in }\F_\ell[Z]/(Z^\ell-1)
       =\F_\ell[Z]/((Z-1)^\ell).
\]
Specifically, for initial pole $b_*$ encode the coefficient of
$1/(z-b_*+t')$ by that of $Z^{t'}$, with $t'$ taken modulo $\ell$.
Translation by $h_i$ multiplies this list by $Z^{h_i}$, and
differencing subtracts the original list.
As $\ell\nmid h_i$ for every $i$, the product has order $b'<\ell$
at one and is nonzero in this ring. Adding a linear Fourier twist
cannot cancel a simple pole. The phase therefore cannot have the
exceptional Artin--Schreier form $R^\ell-R+\text{constant}$.
After collecting equal translates, write the phase with Fourier
twist $h$ as
\[
 R_h(z)=c_*+hz+\sum_{i=1}^{s_0}\frac{a_i}{z-b_i},\qquad
 1\le s_0\le2^{b'},\quad a_i\in\F_\ell^\times ,
\]
where the $b_i\in\F_\ell$ are distinct. Cochrane and Pinner
\cite[Theorem~1.1]{CP}, with $g=1$, give
\[
 \left|\sum_{z\in\F_\ell\setminus\{b_1,\ldots,b_{s_0}\}}
                    \e_\ell(R_h(z))\right|
 \le
 \begin{cases}
 (2s_0-2)\sqrt\ell+1 & (h=0),\\
 2s_0\sqrt\ell & (h\ne0).
 \end{cases}
\]
Indeed their parameters are $M=\ind_{h\ne0}$, $L=2s_0$ and $U=0$.
Every pole has order one, so their condition (1.12) holds.
The actual deleted set is the union of at most $2^{b'}$ translates
of the initial forbidden set. It contains every surviving pole.
Removing the other forbidden residues, including cancelled poles,
costs at most $d\,2^{b'}$ by the triangle inequality. The complete
local sum is therefore bounded by $(d+2)2^{b'}\sqrt\ell$.

By the Chinese remainder theorem and the trivial estimate at primes
of $r_1$, the complete sums modulo $r_0$ are
$\ll(r_0 r_1)^{1/2}J^{o(1)}$. The factor $J^{o(1)}$ absorbs a fixed
constant per prime, since $b'\le200$ and $\omega(r_0)=o(\log J)$,
where $\omega$ counts distinct prime factors. For any interval $I$
of length $O(J)$ the geometric-series estimate gives
\[
 \frac1{r_0}\sum_{h\bmod r_0}
 \left|\sum_{z\in I}\e_{r_0}(hz)\right|
 \ll J/r_0+\log(2r_0).
\]
Fourier inversion on $\Z/r_0\Z$ therefore bounds the last incomplete
sum by
\[
 \ll (1+J/r_0)(r_0r_1)^{1/2}J^{o(1)}\ll J^{1-0.17}.
\]
At each reversal of \eqref{eq:vdC} the saving exponent is at least
half the smaller of the previous saving and $0.0001$, up to $o(1)$.
Even after $200$ steps this gives at least
$10^{-4}\cdot 2^{-200}-o(1)>a_0$ for large $J$. Summation over
the $L$ progressions proves \eqref{eq:cancel}.
\end{proof}

\section{The sieve and the small-root bound}\label{sec:sieve}
We now fix $\beta_0=a_0/1000$ in \eqref{eq:scales} and keep
$Y=\lfloor T\rfloor$. Thus $R\le Y\le B^{1/20}$ for large $B$.
We use Selberg's upper-bound sieve \cite[Ch.~6]{IK}, keeping the
extra divisor sum in \eqref{eq:avgup} inside the estimate.

\begin{lemma}\label{lem:sieve}
There are real coefficients $\lambda_a$, supported on squarefree
$a\le Y$ having all prime factors outside $S$, such that
$\lambda_1=1$, $|\lambda_a|\le B^{o(1)}$ and the weight
\[
 \mathcal B(\alpha)=\left(\sum_{a\mid\Nrm(\alpha)}\lambda_a\right)^2
\]
equals one on the generators \eqref{eq:gen} and satisfies
\begin{equation}\label{eq:sieve}
 \sum_{0<|\alpha|\le CB}\mathcal B(\alpha)
       \sum_{\substack{r\le R\\r\mid\Nrm(\alpha)}}\frac1r
 \ll_f \frac{B^d}{\log B}.
\end{equation}
\end{lemma}

\begin{proof}
For $\ell\notin S$ let $\nu(\ell)$ be the density of $\ell\mid\Nrm(\alpha)$
modulo $\ell$. The product of fields $\OO/\ell\OO$ gives
\[
 1-\nu(\ell)=\prod_{\mathfrak l\mid\ell}
            (1-(\Nrm\mathfrak l)^{-1}),\qquad
 \nu(\ell)=\rho(\ell)/\ell+O_f(\ell^{-2}),
\]
where $\rho$ is the root count in \sref{sec:account}.
On squarefree numbers supported outside $S$, extend $\nu$ and
$g(\ell)=\nu(\ell)/(1-\nu(\ell))$ multiplicatively. With all sums in
the next display restricted to those indices, set
\[
 \mathcal Z=\sum_{a\le Y}g(a),\qquad
 \lambda_b\nu(b)=\mathcal Z^{-1}\sum_{\substack{a\le Y\\b\mid a}}
                         \mu(a/b)\mu(a)g(a).
\]
These coefficients have $\lambda_1=1$ and
$|\lambda_b|\le g(b)/\nu(b)\le B^{o(1)}$. At a prime generator only
the divisor one contributes. To see $\mathcal Z\gg\log Y$, expand the product
of $1+g(\ell)$ for $\ell\le Y^\vartheta$ outside $S$ with $\vartheta>0$ a small
constant. The product is $\asymp\log(Y^\vartheta)$ by the Mertens estimate
for the root field, also obtained by partial summation as in
\eqref{eq:small}. Under its normalized weights the mean of $\log a$
is $\sum_{\ell\le Y^\vartheta,\,\ell\notin S}\nu(\ell)\log\ell
\ll_f\vartheta\log Y$. For small enough $\vartheta$ at least half the weight
lies on $a\le Y$.

Group $r$ by the product $l$ of its distinct prime factors outside $S$.
The sum of $1/r$ in each group is at most $C_S/\phi(l)$, where $\phi$
is Euler's totient. Indeed, the geometric sum over positive
exponents of each $\ell\mid l$ contributes $1/(\ell-1)$, and primes
in $S$ cost at most $\prod_{\ell\in S}(1-1/\ell)^{-1}$.
By positivity replace $r\mid\Nrm(\alpha)$ by
$l\mid\Nrm(\alpha)$. On expanding the square, the density of each
congruence is computed modulo $q=\lcm(l,a,b)\le RY^2$.
Counting its residue classes in the box gives the density times the
volume, with error $O_f(B^{d-1}q)$ since $q<B$.
Summing the errors gives $O(B^{d-1+o(1)}R^2Y^4)$, which saves a power.
Including $\alpha=0$ in this upper bound is harmless.

For the main term, use independent Bernoulli variables $X_\ell$
with means $\nu(\ell)$ to represent the divisibility conditions at
primes outside $S$. In this model the unsquared sum is exactly
\[
 \sum_{b\le Y}\lambda_b\prod_{\ell\mid b}X_\ell
 =\mathcal Z^{-1}\sum_{a\le Y}\mu(a)
      \prod_{\ell\mid a}\frac{X_\ell-\nu(\ell)}{1-\nu(\ell)}
\]
by expansion, with the same restriction on $a$ as above.
Condition on $X_\ell=1$ for $\ell\mid l$ and group by the part of
$a$ prime to $l$. Each resulting coefficient is bounded by
$2^{\omega(l)}/\mathcal Z$, where $\omega(l)$ counts distinct prime divisors.
The remaining products are orthogonal by independence and centering.
Each individual factor has squared norm
$\nu(\ell)(1-\nu(\ell))/(1-\nu(\ell))^2=g(\ell)$.
The conditional second moment is thus at most
$4^{\omega(l)}\mathcal Z^{-2}\sum_{a\le Y}g(a)=4^{\omega(l)}/\mathcal Z$. Multiply by $\nu(l)$, the probability of the
conditioning event. The convergent series
$\sum_l4^{\omega(l)}\nu(l)/\phi(l)$ over the permitted $l$ bounds
the total main term by $O_f(B^d/\mathcal Z)$, since its local factors are
$1+O_f(\ell^{-2})$. This proves \eqref{eq:sieve}.
\end{proof}

\subsection{A Fourier majorant}
By \eqref{eq:error}, a generator with $1\le r\le X$ has $\Phi_j$ in
the arc $[0,X/P]$ enlarged by $B^{-2}$ at both ends on $\T$.
There is a nonnegative trigonometric polynomial
$U(x)=\sum_{|n|\le Y}u_n\e(nx)$ majorizing its indicator with
\begin{equation}\label{eq:majorant}
 \|U\|_\infty\ll1,\qquad u_0\ll X/P+Y^{-1}.
\end{equation}
Indeed enlarge the arc by another $1/Y$ on both sides and convolve
its indicator with the Fej\'er kernel of degree $Y$ and integral one.
Multiply by a fixed constant, since the kernel has mass bounded below
on $[-1/(2Y),1/(2Y)]$. If the arc covers the circle take $U=1$.

\subsection{Proof of Theorem~\ref{thm:near}}
Fix $m$ and remove the $O(B^{d-\eta})$ exceptional generators of
Proposition~\ref{prop:average}. For the remaining small-root generators
every representation counted by $\mathcal A(\alpha)$ has
$\mathcal B(\alpha)=1$ and $U(\Phi_j)\ge1$. By \eqref{eq:avglow}
their number is bounded up to a constant by
\begin{equation}\label{eq:finalsum}
 \frac1{T^d\mathcal R}
 \sum_{0\ne t\in\OO}\varphi(t/T)
 \sum_{(u,v)\in\W}
 \sum_{(j,k)\in\mathcal L}^{*}\mathcal B(\alpha)U(\Phi_j).
\end{equation}
The star requires $\alpha=t^{-1}(ju+kv)\in\OO$ to be admissible,
$p_j$ integral, and $(p_j,M)=1$.

\lead{Constant Fourier coefficient}
Let $\mathcal E_0$ denote the contribution of $u_0$ to \eqref{eq:finalsum}.
By positivity we may drop the integrality and coprimality conditions
on $p_j$. Summing first over $\alpha$ gives
\[
 \mathcal E_0\le
 \frac{u_0}{\mathcal R}\sum_{\alpha\ \mathrm{admissible}}
 \mathcal B(\alpha)\mathcal A(\alpha).
\]
Use \eqref{eq:avgup} and \eqref{eq:sieve} off the exceptional set,
and \eqref{eq:point} and $\mathcal B(\alpha)\le B^{o(1)}$ on it.
This gives
\begin{equation}\label{eq:const}
 \mathcal E_0\ll_f (X/P+Y^{-1})\frac{B^d}{\log B}+B^{d-\eta+o(1)} .
\end{equation}

\lead{The content condition}
Let $\mathcal E_1$ be the contribution of $U-u_0$. To impose the
last condition of \eqref{eq:admone} in $\mathcal E_1$, use the identity
\[
 \ind_{g_\alpha\mid m}=\sum_{a\mid g_\alpha} c_m(a),\qquad
 c_m(a)=\sum_{e\mid(a,|m|)}\mu(a/e).
\]
Truncate to $a\le Y$. Only $\alpha$ with $g_\alpha>Y$ can give an
error. For each of them $|\Nrm(\alpha)|/g_\alpha$ is a positive
integer $\ll B^d/Y$ divisible by $\alpha$ in $\OO$, since
$\alpha^\#/g_\alpha\in\OO$. For each such integer there are only
$B^{o(1)}$ possible $\alpha$ by the divisor bound in \sref{sec:interp},
since $|\alpha|\le CB$ and the integer has norm at most $O_f(B^{d^2})$. For each $\alpha$ the total absolute weight
$\sum_{a\mid g_\alpha}|c_m(a)|$ is at most
$\tau(|m|)\tau(g_\alpha)=B^{o(1)}$, where $\tau$ counts divisors.
Also $\mathcal A(\alpha)\ll\mathcal R B^{o(1)}$ by \eqref{eq:point}
even without the content condition. Using $\|U-u_0\|_\infty\ll1$
\emph{before} separating frequencies, and $\mathcal B(\alpha)\le B^{o(1)}$,
we obtain normalized error $O(B^{d+o(1)}/Y)$. Denote the truncated contribution by
$\mathcal E_1^*$.

\lead{Nonconstant Fourier coefficients}
Expand the frequencies and the sieve square. For fixed $t,u,v,k$
the conditions on $j$ are exactly \eqref{eq:lineone} and
\eqref{eq:linetwo}, with $b$ the least common multiple of the two
sieve indices. There are $O(T^d)$ multipliers and $O(J)$ choices of
$k$. The frequency, the two sieve indices and the content divisor
give $O(Y^4)$ choices. Using $|u_n|\ll1$ and \eqref{eq:cancel}, the
estimate for the truncated contribution becomes
\[
 |\mathcal E_1^*|\ll \frac{T^d WJ\,Y^{4+o(1)} T^{d+3}J^{1-a_0+o(1)}}
               {T^d WJ^2/X_0^d}
 \ll B^d T^{2d+7}J^{-a_0+o(1)}
 \ll B^dJ^{-a_0/2}.
\]
Here $X_0=BT$ and $\beta_0=a_0/1000$ suffice for both degrees.
Let $\mathcal N_m$ count the selected generators of norm $mp$ with
$1\le r\le X$. Combining the last estimate with \eqref{eq:const},
the truncation error and the initial count of exceptions, we obtain
\[
 \mathcal N_m\ll_f \frac{X}{\log P}
       + B^{d-\eta+o(1)}+\frac{B^{d+o(1)}}{Y}+B^d J^{-a_0/2}.
\]
As $J=B^{1/(9/4-\beta_0)}$ and $Y=\lfloor J^{\beta_0}\rfloor$, each of the
last three terms saves a fixed power of $P=B^d$. Summing over the
finitely many $m$ gives \eqref{eq:near}. The proof in degree three
is complete. The appendix supplies the remaining quartic case of
Proposition~\ref{prop:wedges}.\qed

\lead{Effective constants in Theorem~\ref{thm:near}}
For use in \eqref{eq:modulus}, the exceptional contribution from
\sref{sec:average} is $O(P J^{-\beta_0/40+o(1)})$,
since $R=J^{\beta_0/10}$ and the weights cost at most $J^{o(1)}$. The other two errors above are bounded by
$P J^{-\beta_0+o(1)}$ and $P J^{-a_0/2}$. Bound the total subpower
loss in each error by $J^{\beta_0/100}$ for sufficiently large $J$.
Then each error is $O(P J^{-3\beta_0/200})$. Since
$P=J^{d(9/4-\beta_0)}\le J^9$ and $3/200>9/1000$, we may take
$c=\beta_0/1000$ in \eqref{eq:near}.

The sieve constant also depends on the fixed choice $\beta_0=2^{-240}/1000$.
Indeed $\mathcal Z\gg_f\log Y$ and
\[
  \log Y=\beta_0\log J+O(1)
       =\frac{\beta_0}{9/4-\beta_0}\log B+O(1).
\]
Thus replacing $1/\mathcal Z$ by $O_f(1/\log B)$ in
\eqref{eq:sieve} costs a factor $O_f(1/\beta_0)$, carried into
\eqref{eq:near}. We claim no uniformity as $\beta_0$ varies.
These estimates for Theorem~\ref{thm:near} are unconditional.
In particular, for rational $\varrho$ in Corollary~\ref{cor:large}
the strict inequalities in its proof allow a computable rational
$\delta>0$ and a computable threshold for $x$.

To compute the thresholds, use the explicit Mertens bounds
\cite{GL}, the elementary divisor bound and the complete sum estimate
in \sref{sec:cancel}. For example, for any fixed $C,A\ge1$ and
rational $\lambda>0$ one can take a computable constant in
$C^{\omega(n)}\tau(n)^A\ll n^\lambda$. For large primes
$C(j+1)^A\le(C2^A)^j\le p^{\lambda j}$ for all $j\ge1$. For each
remaining prime, $C(j+1)^A p^{-\lambda j}$ decreases beyond a
computable index. The same estimates apply to ideal divisors by
bounding the number of prime ideals above a prime by the field
degree. The count of generators in \sref{sec:interp} uses only
a finite list of bounded-degree polynomials per dyadic box.
The smooth weights may be fixed using explicit bump functions, with Fourier decay bounded by integration
by parts. In Appendix~\ref{sec:quartic} the explicit local inverse near
$1$ gives an effective neighborhood for the change of variables. The tails in the squarefree count and in the
weighted Euler product away from divisor primes are bounded by
computable multiples of $\sum_{n>x}n^{-2}$ and
$\sum_{n>x}n^{-17/10}$, respectively. Finally, the diagonal choice
in Lemma~\ref{lem:family} uses $\tau_i=2^{-i-3}$, $i\ge1$, and
successively larger computable thresholds. Equivalently, one can
fix a sufficiently small rational loss in each subpower bound
before absorbing it in the strict exponent inequalities above.

\appendix
\clearpage
\section{The quartic plane count}\label{sec:quartic}

We prove the quartic case of Proposition~\ref{prop:wedges}. The six
coordinates of a bivector in dimension four satisfy a single quadratic
equation for decomposability. We express this equation as orthogonality
of two vectors in $\Z^3$. We can then count one vector on the plane
perpendicular to the other, with an error controlled on average over
primitive normals. The notation for scales and weights in this appendix
is local.

\subsection{From the Pl\"ucker relation to a dot product}

Let $F$ be the cubic \'etale algebra of equivariant functions on the
three partitions of the four roots into pairs. Mapping a pair to its
partition makes $E/F$ quadratic \'etale, with involution given by
complementation. Put $\Delta=\prod_{i<j}(\xi_j-\xi_i)$. The entries
\[
 c_{ij\mid st}=\operatorname{sgn}(i,j,s,t)\,
             \frac{(\xi_j-\xi_i)(\xi_t-\xi_s)}{\Delta}
\]
are independent of the order within each pair and of the order of
the pairs. A permutation $\sigma$ induced by Galois sends $\Delta$
to $\operatorname{sgn}(\sigma)\Delta$. This accounts for the change
of the sign in the numerator, so the entries are equivariant and
$c\in F^\times$. If $\iota$ denotes complementation, the norm
$\Nrm_{E/F}(x)=x x^\iota$ multiplies complementary coordinates.
This description includes split factors. For $\gamma\in E$ put $d_{ij}=(\xi_j-\xi_i)\gamma_{ij}$. Then
\[
 \Delta\Tr_{F/\Q}(c\,\Nrm_{E/F}\gamma)
       =d_{12}d_{34}-d_{13}d_{24}+d_{14}d_{23}.
\]
For $\gamma\ne0$ this expression vanishes exactly when the alternating matrix has rank two. In
particular $\Tr_{F/\Q}(c)=0$, since $\gamma=1$ is the image of
$1\wedge\xi$ in \eqref{eq:wedge}.

Multiply $c$ by a rational scalar so that $\Tr_{F/\Q}(c\,\cdot)$
is primitive integral on $\OO_F$. For an integral basis
$\omega_1,\omega_2,\omega_3$ define
\[
 a(\alpha)_i=\Tr_{F/\Q}(c\alpha\omega_i),\qquad
 \beta=\sum_i b(\beta)_i\omega_i.
\]
These integral coordinate maps are invertible over $\Q$ by
nondegeneracy of the trace pairing, and
$a(\alpha)\cdot b(\beta)=\Tr_{F/\Q}(c\alpha\beta)$.
The norm maps integral elements to integral elements and respects
congruences modulo every positive integer $m$, since
$m\OO_E\cap\OO_F=m\OO_F$. In integral bases its coordinates are
quadratic forms with integer coefficients. Indeed, the map $x\mapsto
x x^\iota$ has integral coordinates in $\OO_E$, and the saturated
sublattice $\OO_F$ admits an integral basis extending to one of $\OO_E$.

Fix an integer $\kappa_0>10+10/\nu$ and a rational $0<\lambda<10^{-6}/\kappa_0$. Set
\[
 \Lambda=Z^\lambda,\qquad A_y=(Z^2\Lambda)^{1/3},\qquad A_x=Z^2/A_y,\qquad R_*=\Lambda^{1/20}.
\]
Thus $A_y^2=A_x\Lambda$ and $A_x^3\Lambda=Z^4$. We use $A_x$ and $A_y$ as the length scales
of the normal vector and a point on its plane, respectively.
For $x_i,y_i\in\OO_E$ form
\[
 \gamma=\prod_{i=1}^{\kappa_0} x_i y_i,\qquad
 \alpha=\prod_{i=1}^{\kappa_0}\Nrm_{E/F} x_i,\qquad
 \beta=\prod_{i=1}^{\kappa_0}\Nrm_{E/F} y_i .
\]
Restrict $x_i/A_x^{1/(2\kappa_0)}$ and $y_i/A_y^{1/(2\kappa_0)}$ to small fixed
neighborhoods of $1$ in $E\otimes_\Q\R$. Then $|\gamma_{ij}|\asymp Z$
for every pair. Each input has absolute norm $\ll A_x^{3/\kappa_0}<Z^\nu$
for large $Z$, since $(4-\lambda)/\kappa_0<\nu$. This gives the required
prime factor bound for $\Nrm_{E/\Q}\gamma$.

Write $a=a(\alpha)$ and $b=b(\beta)$, with Euclidean lengths
$|a|\asymp A_x$ and $|b|\asymp A_y$. Since
$\Nrm_{E/F}\gamma=\alpha\beta$, the trace condition is $a\cdot b=0$. Each of $a,b,\gamma$ has at most
$Z^{o(1)}$ representations by its respective inputs. For instance,
given $a$, the principal ideal of each field component of each $x_i$
divides the ideal generated there by the nonzero integer
$\Nrm_{F/\Q}\alpha$. Indeed $x_i$ divides $\alpha$ in $\OO_E$
by the norm formula, and $\alpha$ divides $\Nrm_{F/\Q}\alpha$ in
$\OO_F$ by the adjugate identity. This integer has polynomial size
in $Z$. The ideal divisor bound gives $Z^{o(1)}$ choices of ideals.
Two generators in the prescribed box have unit ratio with bounded
absolute values at every embedding. Thus there are only $O(1)$
generators per ideal, uniformly in the dilation.
The other two counts follow in the same way. It therefore suffices
to find $\gg Z^{4-o(1)}$ tuples with $a\cdot b=0$.

\subsection{The two distributions}

Let $S_*$ be a finite set containing all primes $\le 12\kappa_0+6$, all ramified primes,
the primes where $c$ fails to be a unit and the prime divisors of the
determinant of the map $\alpha\mapsto a(\alpha)$. Put $M_*=\prod_{p\in S_*}p^3$.
Let $u(a)$ count the $x$-tuples in the specified boxes with
$x_i\equiv1\bmod M_*\OO_E$ and $|\Nrm_{F/\Q}\alpha|$ squarefree outside $S_*$.
Then
\begin{equation}\label{app:mass}
 \sum_a u(a)\gg A_x^3,\qquad
 u(a)>0\ \Longrightarrow\ a\ \text{is primitive}.
\end{equation}
Indeed, at $p\in S_*$ we have $a\equiv a(1)\bmod p^3$ with $a(1)$
primitive. For $p\notin S_*$, if $p\mid a$ then $\alpha\in p\OO_F$ by invertibility
of the coordinate map modulo $p$. This would imply
$p^3\mid\Nrm_{F/\Q}\alpha$, contrary to squarefreeness.

For the mass bound, the unrestricted boxes contain $\asymp A_x^3$
tuples. By transitivity of the norm,
\[
 |\Nrm_{F/\Q}\alpha|=\prod_i|\Nrm_{E/\Q}x_i|.
\]
For $p\notin S_*$ a square factor at $p$ therefore requires either a
prime ideal of residue degree at least two dividing one input, or two
degree-one prime ideals above $p$ counted with multiplicity among
the inputs. There are $O_{\kappa_0}(1)$ choices. Two factors in the same
input and component impose membership in their product ideal, also
when they coincide. In a field
component of degree $e$, a nonzero element of an integral ideal of
norm $n$ has length $\gg n^{1/e}$ by the norm inequality. Packing
thus gives $O(U^e/n)$ nonzero elements of length $O(U)$, since
a nonempty count forces $U\gg n^{1/e}$. Applying this in each
component with $U=A_x^{1/(2\kappa_0)}$ bounds the proportion lost by
$O(p^{-2})$ uniformly. Here the product of the imposed ideal norms
is at least $p^2$, and the boxes exclude zero in every component.
For any fixed list of primes the limiting proportion is the product
of the local densities by residue counting. All factors are positive
by the local choice $x_i=1$. The product converges to a positive
limit, and the uniform tail bound proves~\eqref{app:mass}.

For the $y$-tuples use a nonnegative smooth real weight $\varphi_*$ of compact support
in the scaled variables, positive at $(1,\ldots,1)$ and supported
sufficiently close to that point. Impose $\beta\equiv1\bmod M_*\OO_F$
and divide by the probability of this congruence for uniform inputs
modulo $M_*$. Let $v(b)$ be the sum of the resulting weights at $b$.
Use Lebesgue measures in integral bases. The pushforward of the real
weight alone on the scaled inputs to $b/A_y$ has a smooth density $\rho$,
positive near $b(1)$ and supported away from zero in each component
of $F\otimes\R$. To see this explicitly, write $s_i=y_i/A_y^{1/(2\kappa_0)}$,
$s_1=v_1+w_1$ with $v_1^\iota=v_1$ and $w_1^\iota=-w_1$, and
$\theta_1=\prod_{i>1}\Nrm_{E/F}s_i$. The output in $F\otimes\R$ is
$\beta/A_y=\theta_1(v_1^2-w_1^2)$. For fixed $w_1,s_2,\ldots,s_{\kappa_0}$ the
absolute Jacobian in $v_1$ is $8|\Nrm_{F/\Q}(\theta_1 v_1)|$ in the same
base coordinates on both sides. The inverse uses the square root
of $\beta/(A_y\theta_1)+w_1^2$ near $1$ in each real or complex component.
This gives a smooth change of variables with bounded derivatives
on a sufficiently small support. Integrating in the remaining
variables gives the asserted density.
Fix this weight first and then shrink the $x$-boxes.
The normalized directions $a/|a|$ are then so close to that of
$a(1)$ that every selected plane $a^\perp$ cuts a disk of fixed
positive radius in a ball about $b(1)$ where $\rho$ is bounded
below. Here we use $a(1)\cdot b(1)=0$.

At $p$ choose the $y_i$ independently with additive Haar probability
on $\OO_E\otimes\Z_p$, conditioning at $p\in S_*$ on
$\beta\equiv1\bmod p^3$. Let $\mathcal D_{p^j}(b)$ be $p^{3j}$ times the
probability of the output lying in the class $b\bmod p^j$. Define
\[
 \mathcal D_1=\psi_1=1,\qquad \psi_{p^j}=\mathcal D_{p^j}-\mathcal D_{p^{j-1}},
\]
and extend both systems multiplicatively. Thus $\mathcal D_q=\sum_{r\mid q}\psi_r$.
Each $\psi_{p^j}$ has mean zero on every class modulo $p^{j-1}$.
For $p\in S_*$ the output is uniform on $1+p^3(\OO_F\otimes\Z_p)$.
By Hensel's lemma each element of this group has a square root in
$(\OO_F\otimes\Z_p)^\times$, including at $2$. In a component above $2$, for a target $u$
one has $v(1-u)\ge3v(2)>2v(2)$, so Hensel's criterion at $1$
applies even with ramification. Multiplying one input by this root
in the base algebra preserves the conditioned measure and multiplies
the output by $u$. This action is transitive on the allowed classes
at each level, giving
\[
 \mathcal D_{p^j}(b)=p^{3\min(j,3)}
    \ind_{b\equiv b(1)\bmod p^{\min(j,3)}}.
\]
In particular $\psi_{p^j}=0$ for $j>3$ at these primes.

For $p\notin S_*$ the components of $F$ at $p$ have residue sizes
$Q_v=p^{f_v}$ with $\sum_v f_v=3$. The distribution factors over
the components. In a split component the valuation is the sum of
$2\kappa_0$ independent geometric variables with tails $Q_v^{-i}$. In an
unramified quadratic field component it is twice the sum of $\kappa_0$
such variables with tails $Q_v^{-2i}$. The unit part is uniform
in each case, since the norm is onto on residue field units and
induces the trace on successive principal unit quotients.
Write $V_v$ for this random valuation and $t$ for the valuation
of the given output class, truncated at $j$. In the split case,
if the sum is at least $i$, the summands dominate some weak
composition of $i$ into $2\kappa_0$ parts. In the field case use a
composition of $\lceil i/2\rceil$ into $\kappa_0$ parts. A union bound gives
$\Pr(V_v\ge i)\le\binom{i+2\kappa_0-1}{2\kappa_0-1} Q_v^{-i}$.
Writing $b_v$ for the component of $\sum b_i\omega_i$ at $v$,
the component density relative to uniform measure is
\[
 \varrho_{v,j}(b_v)=\begin{cases}
 \Pr(V_v=t)\big/\big((1-Q_v^{-1})Q_v^{-t}\big),&t<j,\\
 Q_v^j\Pr(V_v\ge j),&t=j.
 \end{cases}
\]
Thus $\mathcal D_{p^j}=\prod_{v\mid p}\varrho_{v,j}$, where each factor is
$\ll(j+1)^C$ at level $j$ for a fixed $C=C(\kappa_0)$.
It is $1+O(Q_v^{-1})$ on units and stabilizes as soon as $j$ exceeds
the valuation. Hence for uniform $b$ modulo $p^j$,
\begin{equation}\label{app:local}
 \|\psi_{p^j}\|_\infty\ll(j+1)^C,\qquad
 \mathbb E|\psi_{p^j}|\ll(j+1)^C p^{-\max(1,j-1)} .
\end{equation}
At level one this follows by separating the nonunits. At higher
levels a nonzero difference requires some component to vanish
modulo $p^{j-1}$. Enlarging constants covers $S_*$.

Define the approximation and its error by
\[
 v_0(b)=\rho(b/A_y)\sum_{r\le R_*}\psi_r(b),\qquad w(b)=v(b)-v_0(b).
\]
Both $v$ and $v_0$ are $O(Z^{o(1)})$. For $v$ this follows from
multiplicity. For $v_0$ majorize the sum by the product over $p\le R_*$
of $1+\sum_{j\ge1}|\psi_{p^j}(b)|$. Off $S_*$ the local factor is
$1+O(1/p)$ unless $p$ divides the nonzero norm of $\sum_i b_i\omega_i$.
At a divisor prime of valuation $t$ the series stops at $t+1$ and
the factor is $\ll(t+2)^{C+1}$. Mertens' bound and the divisor
bound give the assertion.

\subsection{The main term on a plane}

For $u(a)>0$ write $\mathcal J_r(a)$ for the average of $\psi_r(b)$ over
$a\cdot b\equiv0\bmod r$. We show uniformly that
\begin{equation}\label{app:series}
 \sum_{r\le R_*}\mathcal J_r(a)\gg Z^{-o(1)} .
\end{equation}
These averages are multiplicative. Since $a$ is primitive, one coefficient
is a unit at $p$. Solving for that coordinate shows the plane modulo
$p^j$ has $p^{2j}$ classes and projects uniformly onto each lower level.
At $p\in S_*$ we have $a\cdot b(1)\equiv0\bmod p^3$. For $j\le3$
exactly one of the $p^{2j}$ plane classes carries density $p^{3j}$,
giving plane average $p^j$. The telescoping sum for the full Euler
factor is therefore $p^3$.

For $p\notin S_*$ the valuation of $\Nrm_{F/\Q}\alpha$ is
$\sum_{v\mid p} f_v\,v(\alpha)\le1$, with $v(p)=1$. Thus $\alpha$
is a unit everywhere above $p$ except possibly at one place of
degree one. The same holds for $c\alpha$, since $c$ is a unit above $p$.
At a unit place the local trace functional
$b_v\mapsto\Tr_{F_v/\Q_p}(c\alpha b_v)$ maps $\OO_{F_v}$ onto
$\Z_p$ by the nondegenerate trace pairing on the residue field.

Let $\mathbb E_j$ denote uniform average over the plane classes modulo
$p^j$. Every degree-one component has uniform marginal, since a
different unit place can absorb the equation with a constant number
of choices. For $f_v\ge2$ the plane probability of $b_v\equiv0\bmod p^i$
is at most $p^{-(f_v-1)i}$ for $1\le i\le j$. Indeed, by projection
we may work modulo $p^i$, where the unconditioned probabilities of
this event and the plane equation are $p^{-f_vi}$ and $p^{-i}$,
respectively. Thus at level one the probability of any nonunit is
$O(p^{-1})$. On the complementary event $\psi_p=O(p^{-1})$.
At level $j\ge2$ the difference $\psi_{p^j}$ vanishes unless
some $b_v\equiv0\bmod p^{j-1}$. With~\eqref{app:local} this gives
\[
 |\mathcal J_{p^j}(a)|\ll (j+1)^C p^{-\max(1,j-1)} .
\]

\lead{The first two levels away from the norm}
Suppose also $p\nmid\Nrm_{F/\Q}\alpha$. For $j=1,2$ write
$e_{v,j}=\varrho_{v,j}-1$. Every proper subset of the components
is jointly uniform on the plane, since any omitted component can
absorb the equation. Each $e_{v,j}$ has mean zero under the uniform
measure on its component. Thus in the expansion of
$\mathcal D_{p^j}=\prod_{v\mid p}(1+e_{v,j})$ only the constant and the full
product can have nonzero plane mean. In particular
\[
 \mathcal J_p(a)=\mathbb E_1\prod_{v\mid p}e_{v,1},\qquad
 \mathcal J_{p^2}(a)=\mathbb E_2\prod_{v\mid p}e_{v,2}
             -\mathbb E_1\prod_{v\mid p}e_{v,1}.
\]
The subtraction uses the uniform projection of the plane modulo
$p^2$ onto the plane modulo $p$.

At both levels $e_{v,j}=O(1)$ everywhere and $O(p^{-f_v})$ on
units. If there is a single place, then $f_v=3$ and the plane
probability of a nonunit is $p^{-2}$, since the plane modulo $p$
has $p^2$ classes and just one is zero. If there are at least two
places, the full product is $O(p^{-2})$ on units in all components.
With exactly one nonunit, an event of probability $O(p^{-1})$,
at least one unit contributes $O(p^{-1})$. Two specified nonunits
have probability $p^{-2}$ when there are three places, by joint
uniformity. With only two places simultaneous nonunits again mean
the zero class modulo $p$, of probability $p^{-2}$. Hence both full
products have absolute first moment $O(p^{-2})$ on their respective
planes. This proves $|\mathcal J_p(a)|+|\mathcal J_{p^2}(a)|\ll p^{-2}$.

Consequently
\[
 \sum_{r\ge1}r^{1/10}|\mathcal J_r(a)|\le Z^{o(1)},\qquad
 \prod_p\left(1+\sum_{j\ge1}\mathcal J_{p^j}(a)\right)\gg Z^{-o(1)}.
\]
Indeed, off $S_*$ and the divisors of the norm,
\[
 \sum_{j\ge1} p^{j/10}|\mathcal J_{p^j}(a)|
 \ll p^{-2+2/10}+\sum_{j\ge3}(j+1)^C p^{1-9j/10}
 \ll p^{-17/10}.
\]
At the divisor primes outside $S_*$ the weighted absolute factors
are bounded and the ordinary factors are $1+O(1/p)$. For an explicit lower bound, at every level the plane
probability of a unit in every component is at least $1-3/p$ by
the marginal bounds above. The component densities there are
$(1-Q_v^{-1})^{2\kappa_0-1}$ in the split case and
$(1-Q_v^{-2})^{\kappa_0}/(1-Q_v^{-1})$ in the field case. Since the plane
average of $\mathcal D_{p^j}$ is the partial Euler factor through level $j$,
the full factor is at least
\[
 (1-3/p)(1-1/p)^{6\kappa_0}\ge 1-(6\kappa_0+3)/p\ge 1/2
 \qquad(p\notin S_*).
\]
Thus $S_*$ can be fixed before defining $M_*$. There are $o(\log Z)$
distinct divisor primes since the norm is $Z^{O(1)}$. The tail beyond $R_*$ is at most
$R_*^{-1/10}Z^{o(1)}$, giving~\eqref{app:series}.

\lead{Counting lattice points on the plane}
For primitive $a$ the lattice $\Gamma_a=a^\perp\cap\Z^3$ has
covolume $|a|$. Indeed, adjoining $z\in\Z^3$ with $a\cdot z=1$
to a basis of $\Gamma_a$ gives a unimodular basis of $\Z^3$, and
the distance of $z$ to the plane is $1/|a|$.
Discard $a$ for which its first minimum is below $L_*=\sqrt{A_x} \Lambda^{-1/4}$.
For primitive $b$ with $0<|b|\le L_*$, planar lattice counting gives
$O(A_x^2/|b|+A_x+1)$ possible normals of size $O(A_x)$, by using a reduced
basis of $\Gamma_b$. Summing gives
$O(A_x^2L_*^2+A_xL_*^3)=O(A_x^3\Lambda^{-1/2})$ discarded normals, of total
$u$-mass $o(A_x^3)$ by the multiplicity bound. For each remaining
$a$, reduction gives a
fundamental cell of diameter $O(A_x/L_*)=O(A_y\Lambda^{-1/4})$.
If $a\cdot b\equiv0\bmod r$,
then $b-(a\cdot b)z\in\Gamma_a$ lifts its class. Thus the $r^2$
kernel classes correspond to cosets of $r\Gamma_a$, with cell area
$r^2|a|$ and diameter $O(rA_y\Lambda^{-1/4})$. For $r\le R_*$ this diameter
is $o(A_y)$. In each coset the cells meeting the support have union in
a disk of radius $O(A_y)$ and hence number $O(A_y^2/(r^2|a|))$.
The first derivative bound for $\rho$ gives an error $O(r\Lambda^{-1/4})$
per cell when replacing the value of $\rho(b/A_y)$ by its average.
Using $\|\psi_r\|_\infty\ll r^{o(1)}$ gives
\begin{align}
 \sum_{a\cdot b=0}v_0(b)
 &=\frac{A_y^2}{|a|}\left[
  \left(\int_{a^\perp}\rho(y)\,d\sigma(y)\right)\sum_{r\le R_*}\mathcal J_r(a)
   +O\bigl(\Lambda^{-1/4}R_*^{2+o(1)}\bigr)\right]\nonumber\\
 &\gg \Lambda Z^{-o(1)}. \label{app:plane}
\end{align}
Here $d\sigma$ is Euclidean area measure. The integral is uniformly
positive by the choice of the $x$-boxes, and the error in brackets
is $\Lambda^{-3/20+o(1)}$.

\subsection{A mean square over primitive normals}

Choose a nonnegative smooth function $\chi$ supported on a compact
annulus and at least one on all possible $a/A_x$. We prove that
for some $\eta_*>0$,
\begin{equation}\label{app:variance}
 \sum_{a\ \mathrm{primitive}}\chi(a/A_x)
       \left|\sum_{a\cdot b=0}w(b)\right|^2
       \ll Z^{-\eta_*}A_x^3\Lambda^2 .
\end{equation}
Here $A_x^3\Lambda^2=A_y^6/\Lambda$. On expanding, parallel $b,b'$ with primitive
direction of length $\asymp U$ contribute at most
\[
 Z^{o(1)}U^3(A_y/U)^2(A_x^2/U+A_x)\ll Z^{o(1)}A_y^2A_x^2
\]
per dyadic $U\ll A_y$, saving a factor $\Lambda$ up to $Z^{o(1)}$.

For independent $b,b'$ write $g$ for the gcd of the coordinates
of $b\times b'$. The primitive normals are $\pm(b\times b')/g$.
Set $\chi_1(x)=\chi(x)+\chi(-x)$. For a nonzero contribution in the
original sum we have $g\ll A_y^2/A_x=\Lambda$. Insert
$\ind_{g=l}=\sum_{e:\,le\mid g}\mu(e)$ for $l\ll \Lambda$.
This gives the remaining contribution
\[
 \sum_{l\ll \Lambda}\sum_{e\ge1}\mu(e)
 \sum_{\substack{b,b'\ \mathrm{independent}\\ l e\mid b\times b'}}
 w(b)w(b')\chi_1\!\left(\frac{b\times b'}{A_xl}\right).
\]
In this expanded sum an individual term need only satisfy $le\mid g$,
so $g$ may now exceed the original cutoff. The terms $e>\Lambda^2$ cost
$O(Z^{o(1)}A_y^6/\Lambda^2)$. Indeed, $g\ge le>\Lambda^2$ forces the primitive
normal $n$ to have length $O(A_y^2/\Lambda^2)$.
Its plane has second minimum $O(A_y)$ whenever it contributes, hence
$O(A_y^2/|n|)$ points of length $O(A_y)$. The sum of the squares
is $\ll A_y^4\sum_{0<|n|\ll A_y^2/\Lambda^2}|n|^{-2}\ll A_y^6/\Lambda^2$. The weights
and the number of divisor choices per pair cost $Z^{o(1)}$. After truncation we may include parallel pairs since
$\chi_1(0)=0$.

Put $q=l e\ll \Lambda^3$ and define
\[
 W_q(b)=\sum_{\substack{r\mid q\\r>R_*}}\psi_r(b),\qquad
 I_l=\int_{\R^3\times\R^3}\rho(x)\rho(y)
       \chi_1\!\left(\frac{\Lambda}{l}\,x\times y\right)\,dx\,dy .
\]
For each $l,e$ the inner sum is
\begin{equation}\label{app:projection}
 A_y^6 I_l\,\mathbb E_{b,b'\bmod q}
 \left[\mathbf 1_{q\mid b\times b'}W_q(b)W_q(b')\right]
 +O(A_y^6\Lambda^{-6}),
\end{equation}
where the two classes in the expectation are independent and uniform.

\lead{The four sums}
Write $v_r^\circ(b)=\rho(b/A_y)\psi_r(b)$. The expansion of the two
weights is
\begin{align*}
 w(b)w(b')={}&v(b)v(b')
     -\sum_{r\le R_*}v_r^\circ(b)v(b')
     -\sum_{s\le R_*}v(b)v_s^\circ(b')\\
 &+\sum_{r,s\le R_*}v_r^\circ(b)v_s^\circ(b').
\end{align*}
For $v$ the summation runs over the $6\kappa_0$ input coordinates $y$.
Write $L_y=A_y^{1/(2\kappa_0)}$ and $\mathcal T(y)=b(\prod_i\Nrm_{E/F}y_i)$.
This integral polynomial map is homogeneous of degree $2\kappa_0$.
The real weight is $\varphi_*(y/L_y)$ and the arithmetic weight is
\[
 \frac{\ind_{\mathcal T(y)\equiv b(1)\bmod M_*}}
      {\Pr_{z\bmod M_*}(\mathcal T(z)\equiv b(1)\bmod M_*)} .
\]
Fixing $y\bmod M_*q$ fixes this weight and the output modulo $q$.

For $v_r^\circ$ the summation runs over the three output coordinates
$b$ with real weight $\rho(b/A_y)$ and arithmetic weight $\psi_r(b)$.
Partition into classes modulo $M_*qr$. Any common multiple of $q$ and
$r$ would do. The product $M_*qr$ refines the partition modulo
$\lcm(M_*q,r)$, so each old class splits into the same number of new
ones and normalized averages are unchanged. No congruence modulo
$M_*$ is imposed on these model terms.

In either summation the volume multiplier is $A_y^3$, since
$L_y^{6\kappa_0}=A_y^3$. The real measure on the scaled output has density
$\rho$ in both descriptions, directly for $v_r^\circ$ and by
pushforward for $v$, as $\mathcal T(y)/A_y=\mathcal T(y/L_y)$.
In each of the four sums let $m_1,m_2$ be the respective moduli
and $n_1,n_2$ the dimensions. Both moduli are $O_{M_*}(\Lambda^4)$.
On fixing a class pair the test $q\mid b\times b'$ and the two
arithmetic weights are constant. The remaining smooth integrand
has fixed compact support and first derivatives $O(\Lambda)$ because the
argument of $\chi_1$ contains the factor $\Lambda/l$. The maximum mesh is
$\delta\ll_{M_*} \Lambda^4/L_y$. Thus before imposing the test and the
arithmetic weights, and after division by $A_y^6$, each class pair
contributes
\[
 \frac{I_l+O(\Lambda\delta)}{m_1^{n_1}m_2^{n_2}} .
\]
Indeed the integral is $I_l$ for all four sums, and integration
of the derivative bound on each cell gives the stated error.
The absolute arithmetic weights are $O_{M_*}(\Lambda^{o(1)})$ by
\eqref{app:local} and the divisor bound. Summing over all classes
and the $(1+\lfloor R_*\rfloor)^2$ choices of terms gives normalized
error
\[
 \ll_{M_*} (1+R_*)^2 \Lambda^{5+o(1)}A_y^{-1/(2\kappa_0)}\ll \Lambda^{-6},
\]
since $A_y^{1/(2\kappa_0)}=\Lambda^{(2+\lambda)/(6\kappa_0\lambda)}$.

\lead{Projection to output classes}
For $v$ the normalized mass of a class $c_0\bmod q$ is
$q^{-3}\mathcal D_q(c_0)$ by the Chinese remainder theorem. This includes
primes common to $M_*$ and $q$. At such a prime with $p^i\parallel q$,
start with uniform inputs modulo $p^{i+3}$, impose the output
congruence modulo $p^3$ and read off its class modulo $p^i$.

For $v_r^\circ$ take $b$ uniform modulo $M_*qr$. Then
\[
 \mathbb E\big[\psi_r(b)\mid b\equiv c_0\bmod q\big]
 =\begin{cases}
 \psi_r(c_0),&r\mid q,\\
 0,&r\nmid q .
 \end{cases}
\]
In the first case $c_0$ determines the weight. Otherwise take
$p^j\parallel r$ with $i=v_p(q)<j$. Conditional on the class
modulo $p^i$, the lifts modulo $p^j$ are uniform. In every class
modulo $p^{j-1}$ the mean of $\mathcal D_{p^j}$ is $\mathcal D_{p^{j-1}}$ by summing
the probabilities over its $p^3$ lifts. Thus $\psi_{p^j}$ has mean zero
there and hence also modulo $p^i$. The other prime factors remain
independent of this one by the Chinese remainder theorem.

It follows that the model has mass $q^{-3}V_q(c_0)$ with
$V_q=\sum_{r\mid q,\,r\le R_*}\psi_r$. Apart from $q^{-6}$ the four
signed masses at $(c_0,c_1)$ therefore sum to
\[
 \begin{aligned}
 &\mathcal D_q(c_0)\mathcal D_q(c_1)-V_q(c_0)\mathcal D_q(c_1)
   -\mathcal D_q(c_0)V_q(c_1)+V_q(c_0)V_q(c_1)\\
 &\hspace{24mm}=W_q(c_0)W_q(c_1),
 \end{aligned}
\]
using $\mathcal D_q-V_q=W_q$. Summing over classes with $q\mid c_0\times c_1$
gives~\eqref{app:projection}.

\lead{Bounding the projected sum}
For $g_q=\gcd(q,b_1,b_2,b_3)$ the conditional probability of
$q\mid b\times b'$ given $b$ is $g_q^2/q^2$. Indeed, at each prime
power an invertible linear change carries $b$ to $(g_q,0,0)$ modulo
that prime power. Such a change preserves the vanishing of all
two-by-two minors by invertibility on the exterior square. The last two coordinates of the transformed $b'$
must then be divisible by the corresponding part of $q/g_q$.
Under uniform measure we have
\[
 \mathbb E g_q^{5/2}\le\sum_{r\mid q}r^{-1/2}\ll q^{o(1)},\qquad
 \mathbb E|\psi_r|^5\ll r^{-1/2+o(1)}\quad(r\mid q).
\]
The first bound uses $\Pr(r\mid b)=r^{-3}$. For the second combine
the two bounds in~\eqref{app:local} and use $\max(1,j-1)\ge j/2$.
Bound $|W_q(b')|$ by $q^{o(1)}$ and apply H\"older's inequality
with exponents $5/4$ and $5$ to $g_q^2|\psi_r(b)|$. Thus the absolute
value of the expectation in~\eqref{app:projection} is at most
\[
 q^{-2+o(1)}\sum_{\substack{r\mid q\\r>R_*}}
   (\mathbb E g_q^{5/2})^{4/5}(\mathbb E|\psi_r|^5)^{1/5}
 \ll q^{-2+o(1)}R_*^{-1/10}.
\]

Finally $I_l\ll(l/\Lambda)^2$ because $x$ stays away from zero
and $y$ lies within $O(l/\Lambda)$ of the line through $x$. Thus
\[
 \sum_{l\ll \Lambda}\sum_{e\le \Lambda^2}(l/\Lambda)^2(l e)^{-2}\ll \Lambda^{-1}.
\]
There are $O(\Lambda^3)$ pairs $(l,e)$ after truncation, so the total error
from Riemann summation is $O(A_y^6\Lambda^{-3})$. Relative to $A_y^6/\Lambda$ the
combined bound, including the parallel pairs and the discarded tail, is
\[
 \ll Z^{o(1)}(\Lambda^{-1}+R_*^{-1/10}+\Lambda^{-2}).
\]
Since $R_*=\Lambda^{1/20}$ and $\Lambda=Z^\lambda$, this is
$O(Z^{-\lambda/200+o(1)})$. Thus \eqref{app:variance} holds, for
example, with $\eta_*=\lambda/400$.

By multiplicity, $\sum_a u(a)^2\ll A_x^3Z^{o(1)}$. On the retained
normals, Cauchy--Schwarz and~\eqref{app:variance} bound the cost of
replacing $v_0$ by $v$ by $O(A_x^3\Lambda Z^{-\eta_*/3})$. Equations
\eqref{app:mass} and~\eqref{app:plane} give a main term
$\gg A_x^3\Lambda Z^{-o(1)}=Z^{4-o(1)}$. The actual weights are nonnegative
and bounded per tuple, so this is also a lower bound up to a constant
for the number of tuples. Dividing by the $Z^{o(1)}$ multiplicity
of $\gamma$ proves the quartic assertion of
Proposition~\ref{prop:wedges}.\hfill$\square$
\clearpage
\begingroup
\small
\phantomsection

\endgroup

\end{document}